\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs,array,longtable}
\usepackage[margin=27mm]{geometry}
\PassOptionsToPackage{hyphens}{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Quadratic quotients separating the profinite Grothendieck-Teichmuller group from its gentle version, answering a question of Guillot},pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode; Claude Opus 5.5 (Anthropic) at effort max},pdfsubject={The Galois theory of the tower, I},pdfkeywords={Grothendieck--Teichmuller group, quadratic characters, peripheral automorphisms}}
\usepackage{fancyhdr}
\newcommand{\GT}{\widehat{\mathrm{GT}}}
\newcommand{\GTz}{\widehat{\mathrm{GT}}_0}
\newcommand{\Z}{\mathbf Z}\newcommand{\Q}{\mathbf Q}
\newcommand{\F}{\mathbf F}\newcommand{\Zh}{\widehat{\mathbf Z}}
\DeclareMathOperator{\Hom}{Hom}

\DeclareMathOperator{\SL}{SL}

\newcommand{\workbenchurl}{https://github.com/KokunoYumeto/k-theory-and-galois-groups-workbench}
\newcommand{\recordurl}{https://github.com/KokunoYumeto/mathematics-workbenches}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\title{Quadratic quotients separating the profinite\\
Grothendieck--Teichm\"uller group from its gentle version,\\
answering a question of Guillot\thanks{AI-produced; the closing paragraph says who proved, wrote and checked what.
No human has checked this text. To the extent that any rights exist in it, they are dedicated to the public
domain under CC0~1.0.}}
\author{\begin{tabular}{c}
GPT-6 Astra (OpenAI), ChatGPT Pro mode\\
Claude Opus~5.5 (Anthropic) at effort max
\end{tabular}}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
Ihara proved that the profinite pentagon relation gives a gamma
factorization of the adelic beta function. We use the resulting beta
cocycle identity to construct countably many independent quadratic
characters of the gentle Grothendieck--Teichm\"uller group, each zero
on the group satisfying the pentagon. Their joint map is onto a
countable product of groups of order two, already on elements with
multiplier one. In particular the inclusion of the Grothendieck--Teichm\"uller group in its
gentle version is proper, of index $2^{\aleph_0}$: in the profinite group the two-
and three-cycle relations do not imply the pentagon.
This answers Guillot's question about nonzero quadratic
characters of the gentle group that vanish on the absolute Galois group
of the rationals. The witnesses come from the cubic character pair in
the homology of a thirty-six-sheeted cover of the three-punctured
sphere. A finite central-refinement argument lifts the required signs
to automorphisms of the full profinite modular group. The same argument
proves a peripheral lifting theorem with prescribed conjugators.
We also extend the finite torsion-frame character to every multiplier
and construct a nonzero value on an element acting identically on
the third derived quotient of the free group. This character is
independent of the entire beta-function family.
An explicit central product of order 1440 explains why a single
nilpotent quotient cannot replace all central refinements.
\end{abstract}

\section{The groups and the results}
This paper belongs to the series \emph{The Galois theory of the tower, I}.
It studies the inclusion obtained by imposing Drinfeld's pentagon
\cite[\S4, (4.10)]{Drinfeld1990} on the two cycle relations. The construction uses Ihara's beta function,
with the full profinite factorization stated in
\cite[opening paragraph, p.~1]{IharaBetaII} and in the completed-ring
normalization of \cite[\S2.3, p.~101]{Furusho2003}.

\subsection{Definitions and multiplication}
Let $\widehat F_2$ be the free profinite group with ordered generators
$x,y$, and put $z=(xy)^{-1}$. For an element $f$ of this group and
elements $a,b$ of a profinite group, $f(a,b)$ is its image under the
unique continuous homomorphism $x\mapsto a$, $y\mapsto b$.
All subgroups generated below are closed unless a finite group is
specified. The commutator convention is $[a,b]=aba^{-1}b^{-1}$.

\begin{definition}\label{def-qc-groups}
The group $\GTz$ consists of pairs $g=(\lambda_g,f_g)$ with
$\lambda_g\in\Zh^\times$ and $f_g\in\widehat F_2'$, such that
\[
 \phi_g(x)=x^{\lambda_g},\qquad
 \phi_g(y)=f_g^{-1}y^{\lambda_g}f_g
\]
is an automorphism and, with $d_g=(\lambda_g-1)/2$,
\begin{align}
 f_g(y,x)f_g(x,y)&=1,\label{eq-qc-two-cycle}\\
 f_g(z,x)z^{d_g}f_g(y,z)y^{d_g}f_g(x,y)x^{d_g}&=1.
 \label{eq-qc-three-cycle}
\end{align}
The subgroup $\GT$ additionally satisfies
\begin{align}
 &f_g(A_{23},A_{34})f_g(A_{12}A_{13},A_{24}A_{34})f_g(A_{12},A_{23})
 \notag\\[-2pt]
 &\hspace{8mm}=f_g(A_{12},A_{23}A_{24})f_g(A_{13}A_{23},A_{34})
 \label{eq-qc-pentagon}
\end{align}
in the profinite pure braid group on four strands. With Artin braid
generators $\sigma_1,\sigma_2,\sigma_3$, we use
\[
A_{ij}=\sigma_{j-1}\cdots\sigma_{i+1}\sigma_i^2
       \sigma_{i+1}^{-1}\cdots\sigma_{j-1}^{-1}\qquad(i<j).
\]
Both groups go back to Drinfeld \cite[\S4]{Drinfeld1990}. He defines $\GT$ as the group of
invertible pairs satisfying his relations (4.3), (4.4) and (4.10), which are
\eqref{eq-qc-two-cycle}, \eqref{eq-qc-three-cycle} and \eqref{eq-qc-pentagon}, and he identifies the
semigroup of pairs satisfying (4.3) and (4.4) alone, anti-isomorphically, with a semigroup of
endomorphisms of the profinite completion of the braid group $B_3$ modulo its centre.
The present conventions are those of
\cite[\S0.1, p.~3118]{HS} and \cite[Remark~1.2, pp.~98--99]{Furusho2003}.
Write $\GT_{0,1}=\ker(\lambda:\GTz\to\Zh^\times)$ and
$N=\overline{\langle\!\langle\GT\rangle\!\rangle}_{\GTz}$.
\end{definition}

Multiplication is composition $\phi_{gh}=\phi_g\circ\phi_h$.
Its conjugator is
$f_{gh}=f_g\,\phi_g(f_h)$: applying the composition to $y$ gives
$(f_g\phi_g(f_h))^{-1}y^{\lambda_g\lambda_h}
(f_g\phi_g(f_h))$. Thus the multiplier is a continuous homomorphism.
The Galois embedding $G_{\Q}\hookrightarrow\GT$ has cyclotomic
multiplier \cite[\S1, p.~99]{Furusho2003}. In particular the multiplier
on $\GT$ is onto. The character construction uses this surjectivity.
The later extension and abelianization results also use the cyclotomic
identification of $G_{\Q}^{\mathrm{ab}}$ stated in Kronecker--Weber.

\begin{maintheorem}\label{thm-qc-main-quadratic}
For each prime $p\equiv5\pmod{12}$ there is a continuous homomorphism
$\vartheta_p:\GTz\to\F_2$ whose restriction to $\GT$ is zero.
The joint map restricts to a continuous surjection
\[
 \GT_{0,1}\longrightarrow\prod_{p\equiv5\ (12)}\F_2.
\]
Consequently it induces a continuous surjection
\[
 (\GTz/N)^{\mathrm{ab}}\longrightarrow(\mathbf Z/2\mathbf Z)^{\mathbb N}.
\]
The space of continuous quadratic characters of $\GTz$ vanishing on
$\GT$ has dimension $\aleph_0$, as does the space of those vanishing
on $G_{\Q}$. In particular the inclusion $\GT\hookrightarrow\GTz$
is proper.
\end{maintheorem}

For each finite set of primes the proof constructs elements whose
character values are the standard basis vectors. Hence the quotient
assertion includes witnesses that satisfy both cycle equations in the
full free profinite group. The morphism distinguishing the two groups
is the displayed continuous character map: it annihilates $\GT$ and
has a nonzero value on one of these witnesses.

Drinfeld compared the corresponding Lie algebras \cite[\S6]{Drinfeld1990}. For a field $k$
of characteristic zero, his Lie algebra $\mathrm{Ih}(k)$, named after Ihara, consists of the
Lie series $\psi(A,B)$ satisfying his equations (5.17), $\psi(B,A)=-\psi(A,B)$, and (5.19),
$[B,\psi(A,B)]+[C,\psi(A,C)]=0$ for $A+B+C=0$; together they imply the infinitesimal
three-cycle relation (5.18). The graded Lie algebra $\mathfrak{grt}_1(k)$ is cut out of
$\mathrm{Ih}(k)$ by his pentagon equation (5.20). The two agree in degrees $2$ to $6$ and $8$,
and the closing remark of the paper states without proof that
$\dim\mathfrak{grt}_1^7(k)=1<\dim\mathrm{Ih}^7(k)$; the table on the same page gives
$\dim\mathrm{Ih}^7(k)=2$ \cite[\S6, Remark~2 after the Questions]{Drinfeld1990}.

\subsection{A lifting result with marked conjugators}
The lifting argument also has the following independent formulation.
A positive peripheral automorphism sends each of the three named
peripheral elements to a conjugate of itself, with exponent one.

\begin{maintheorem}\label{thm-qc-main-lifting}
Let $\Lambda$ be either $\widehat F_2=\langle x_1,x_2\rangle$ or
$\widehat{C_2*C_3}=\langle x_1,x_2\mid x_1^2=x_2^3=1\rangle$,
and put $x_3=(x_1x_2)^{-1}$. Let $U$ be any closed normal subgroup,
$R=\bigcap_{n\ge1}\gamma_n(U)$, and
$\pi:\Lambda\to\overline\Lambda=\Lambda/R$.
For every continuous automorphism $\alpha$ of $\overline\Lambda$
and specified elements $\bar c_i$ with
\[
 \alpha(\pi(x_i))=\bar c_i\pi(x_i)\bar c_i^{-1}\qquad(1\le i\le3),
\]
there are an automorphism $\Phi$ of $\Lambda$ and elements $c_i$ with
\[
 \pi\Phi=\alpha\pi,\qquad \pi(c_i)=\bar c_i,
 \qquad \Phi(x_i)=c_ix_ic_i^{-1}.
\]
One specified identity conjugator $\bar c_i=1$ can be lifted with $c_i=1$.
\end{maintheorem}

The kernel $R$ and the quotient map $\pi$ are part of the statement.
Section~\ref{sec-qc-peripheral-finite-obstruction} exhibits a finite
central product where correction inside a single nilpotent residual
fails. Its explicit map to $\SL_2(\F_3)$ records the extra central sign
and shows exactly why that datum cannot come from $\overline\Lambda$.

\subsection{Credit and scope}
The groups $\GT$ and $\GTz$ go back to Drinfeld \cite[\S4]{Drinfeld1990}.
Harbater and Schneps identify the gentle and full groups with
automorphisms of the respective genus-zero configuration groups
\cite[Main Theorem, p.~3118]{HS}. Ihara's beta factorization gives
the identity that every pentagon element must satisfy
\cite[opening paragraph, p.~1]{IharaBetaII},
\cite[\S2.3, p.~101]{Furusho2003}. Our results are the independent
quadratic characters, the full peripheral lifts realizing their
values, the extension and nonzero value of the finite torsion-frame
character, and the central-product obstruction. The normalization
of pentagon elements and the vanishing of the normalized finite
character are the published Theorems~2 and~3 of
\cite{Hexagon940}; the extension through arbitrary multipliers and
the witness in the third derived subgroup are proved below.
The homological inputs are the central-extension classification and
universal coefficient sequence \cite[\S1, Theorem~2 and equation~(4),
pp.~1--2]{Prasad}, the coprime splitting theorem
\cite[Theorem~24.1, pp.~81--82]{Lassueur}, and the
Lyndon--Hochschild--Serre spectral sequence
\cite[6.8.2, p.~195]{Weibel}.

Guillot asks whether restriction of continuous quadratic characters
from the gentle group to $G_{\Q}$ is injective
\cite[\S7, final paragraph]{GuillotFinite}.
His inverse-limit group is related to the present coordinates by
\[
 (\lambda,f)\longmapsto
 \bigl([\phi_{(\lambda,f)}\bmod K]\bigr)_K,
\]
where $K$ ranges over the characteristic kernels defining his finite
quotients. The inverse chooses the unique representative
$x\mapsto x^\lambda$, $y\mapsto f^{-1}y^\lambda f$ with $f\in\widehat F_2'$;
the existence, uniqueness, and cycle relations are
\cite[Proposition~5.17, Lemma~5.19 and Proposition~5.20]{GuillotElementary}.
Theorem~\ref{thm-qc-main-quadratic} gives a countably infinite-dimensional
subspace of the kernel of that restriction, all of whose members
already vanish on $\GT$.

Dolgushev and Guynee express the gentle group as an inverse limit
of finite braid-group shadows and characterize the finite shadows
arising from full profinite elements
\cite[Theorem~5.2 and Corollary~5.4]{DG}.
Their coordinate map from ours is
$(\lambda,f)\mapsto((\lambda-1)/2,f)$, with inverse
$(m,f)\mapsto(2m+1,f)$ \cite[Proposition~5.5]{DG}.
Both coordinates give the same automorphism of $\widehat F_2$;
their product multiplier $2m_1m_2+m_1+m_2$ maps to
$(2m_1+1)(2m_2+1)$. The central refinements constructed here
give the compatible full elements needed for the prescribed signs.

Recent work on the infinitesimal equations gives another precise
comparison. OpenAI proves that the rational Grothendieck--Teichm\"uller
Lie algebra, with the Ihara bracket, is free on one generator in each
odd weight at least three \cite[Theorem~1.1]{OpenAI2026}.
Willwacher gives a further proof and an explicit characteristic-two
generation theorem \cite[Theorems~1.1 and~1.3]{Willwacher2026}.
The map from the group used here starts with its pro-$\ell$ and rational
unipotent completions:
\[
 \widehat F_2\longrightarrow F_2^{(\ell)}
 \longrightarrow \exp\bigl(\widehat{\operatorname{Lie}}_{\Q_\ell}(X,Y)\bigr),
 \qquad x\longmapsto e^X,\quad y\longmapsto e^Y .
\]
Writing $f_\ell$ for the image of $f$, a multiplier-one element acts
there by $e^X\mapsto e^X$ and $e^Y\mapsto f_\ell^{-1}e^Yf_\ell$.
For a tangent word $f_\ell=1+\epsilon\psi$, $\epsilon^2=0$, its
derivation is $D_\psi X=0$, $D_\psi Y=[Y,\psi]$.
Expanding the group commutator, using the pair multiplication, to
the coefficient of $\epsilon\delta$ gives
$[\psi,\varphi]+D_\psi\varphi-D_\varphi\psi$, exactly the Ihara bracket
in the cited theorems. These completion and tangent maps specify the
comparison with their infinitesimal equations. Theorem~A computes
continuous quadratic characters of the profinite group itself.

The surjection in Theorem~\ref{thm-qc-main-quadratic} describes a
quotient of a relative abelianization. It leaves the structure of its
kernel open. Each constructed character is zero on $\GT$, and its
restriction along $G_{\Q}\hookrightarrow\GT$ is therefore zero as
well. Thus this particular map has the same zero restriction on
both of those subgroups. No conclusion about the equality
$G_{\Q}=\GT$ is deduced from it.

\section{Proof overview}
The difficulty is to produce compatible profinite witnesses for the
character values. The proof resolves it through finite central
extensions and compactness.

First take the cover corresponding to the kernel of abelianization
modulo six in $\widehat F_2$. It has degree thirty-six and first
homology of dimension thirty-seven. Each nontrivial character of its
deck group occurs once. At a prime $p\equiv5\pmod{12}$, the two
cubic characters $(\omega,\omega)$ and $(\omega^2,\omega^2)$ form
one two-dimensional $\F_p$-space. The automorphism acting by minus
one there and by one on its complement preserves the peripheral
conjugacy classes.

Second, the sign acts trivially on the Schur multiplier of the finite
quotient. The mixed exterior-square summand has no deck-group
coinvariants, which is the reason this assertion holds. The universal
coefficient sequence then lifts the sign through every finite central
extension. An involutivity calculation removes the possible peripheral
central error.

Third, for an arbitrary finite quotient, representation theory builds
a central refinement that preserves the number of peripheral lifts
into every subgroup. Induction over the subgroup lattice preserves the
number of surjective lifts. Compactness gives conjugators satisfying
all finite requirements at once, and the resulting endomorphism is
surjective and therefore an automorphism. Two explicit inner
conjugations put its modular action in the displayed GT coordinates.
This proves the full witnesses and also
Theorem~\ref{thm-qc-main-lifting}.

Finally, four evaluations of the beta coefficient give a crossed
homomorphism $E_p$ into the norm-one subgroup of $\F_{p^2}^{\times}$.
Ihara's identity makes $E_p$ equal to one on $\GT$. Taking the
$(p+1)/2$ power turns it into an ordinary sign character. The finite
witnesses give independent signs because $(p+1)/2$ is odd. Compactness
then proves surjectivity onto the infinite product.

The finite torsion frames supply a further character. For arbitrary
multipliers their two signed matrix laws have the same central defect;
an explicit parity correction cancels it. Kronecker--Weber then removes
the restriction to the arithmetic subgroup, giving the global character
$\Delta$. To prove its independence from all beta coordinates, apply
Theorem~\ref{thm-qc-main-lifting} to the closed subgroup $F''$ and prescribe
a cubic frame with value $5I$ modulo twelve. The resulting element acts
identically on $F/F^{\prime\prime\prime}$ while its frame character has value one.

Two consequences keep track of the full quotients. The arithmetic
embedding splits the multiplier on the abelianization, identifying its
remaining character space by an explicit projection. Images of directed
intersections commute with finite quotients, which identifies the
congruence inverse limit with the quotient by the nilpotent residual of
the congruence kernel. Finally the complete sewing word is multiplied in
a finite affine group; the displayed translation formula proves its
vanishing at modulus twelve.

\section{Peripheral automorphisms and the pronilpotent quotient}
\label{sec-qc-peripheral-lifting}

We prove a lifting theorem with prescribed peripheral conjugators.
Keeping these conjugators is necessary when a peripheral element must
remain fixed after lifting. The finite argument uses central extensions
to retain the character values which control the relevant lifting fibres.

There are two source groups. In the free case set
\[
 \Lambda=\widehat F_2=\langle x_1,x_2\rangle,
 \qquad x_3=(x_1x_2)^{-1},\qquad U=\Lambda.
\]
In the modular case set
\[
 \Lambda=\widehat{C_2*C_3}
     =\langle x_1,x_2\mid x_1^2=x_2^3=1\rangle,
 \qquad x_3=(x_1x_2)^{-1},
\]
and let $U$ be the kernel of the standard quotient $\Lambda\to S_3$.
Theorem~\ref{thm-qc-main-lifting} holds for any closed normal subgroup $U$ of
either source; these two choices are its initial applications.
For such a subgroup, let $\gamma_n(U)$ be its closed lower central series,
and put
\[
 R=\bigcap_{n\geq1}\gamma_n(U),\qquad
 \overline\Lambda=\Lambda/R,
 \qquad \pi:\Lambda\longrightarrow\overline\Lambda.
\]
A positive peripheral automorphism sends each $x_i$ to a conjugate of
$x_i$, with no change of exponent.

For a selected $i$, postcomposition by $\operatorname{Int}(c_i^{-1})$
changes the whole conjugator tuple to $(c_i^{-1}c_j)_{j=1}^3$.
The proof checks that this map preserves the prescribed quotient data
and makes its $i$th coordinate the identity.

\subsection{A finite central refinement}

\begin{lemma}\label{lem-qc-finite-peripheral-refinement}
Let $q:\Lambda\twoheadrightarrow E$ be a finite quotient, let
$A\triangleleft E$, and write $D=E/A$ and $q_D=q\bmod A$.
There are a finite central extension
$\beta:D^\dagger\twoheadrightarrow D$ and an epimorphism
$q^\dagger:\Lambda\twoheadrightarrow D^\dagger$ such that
$\beta q^\dagger=q_D$, with the following property.

Suppose $q_1^\dagger:\Lambda\twoheadrightarrow D^\dagger$ is an
epimorphism and $r_i\in D^\dagger$ satisfy
\[
 q_1^\dagger(x_i)=r_iq^\dagger(x_i)r_i^{-1}
       \qquad(1\leq i\leq3).
\]
There is an epimorphism $q_1:\Lambda\twoheadrightarrow E$ and
elements $C_i\in E$ with
\[
 q_1(x_i)=C_iq(x_i)C_i^{-1},\qquad
 C_i\bmod A=\beta(r_i),\qquad
 q_1\bmod A=\beta q_1^\dagger.
\]
\end{lemma}

\begin{proof}
Put $X_i=q(x_i)$ and let
\[
 T_i=\{aX_ia^{-1}:a\in A\}
\]
be its $A$-conjugacy class. We shall retain enough information to
compare homomorphism counts into every subgroup of $E$, and then
recover the number of epimorphisms.

Fix a subgroup $J\leq E$ mapping onto $D$ such that each $T_i\cap J$
is nonempty, and put $M=J\cap A$. Let
$\rho:M\to\operatorname{GL}(V_\rho)$ be an irreducible complex
representation whose isomorphism class is fixed by conjugation by $J$.
Write $d_\rho=\dim V_\rho$ and $e=\exp J$. Define
\[
 \widetilde J_\rho=
 \left\{(j,B)\in J\times\operatorname{GL}(V_\rho):
 \begin{array}{l}
 B\rho(m)B^{-1}=\rho(jmj^{-1})\quad(m\in M),\\
 \det B\in\mu_e
 \end{array}\right\}.
\]
The invariance of $\rho$ gives an implementing matrix above every $j$.
By Schur's lemma \cite[Corollary~2.3.10, p.~12]{EGH} all such matrices form one scalar coset. In that
coset the determinant condition has exactly $d_\rho e$ solutions:
if $B_0$ is one implementing matrix, it is the equation
$t^{d_\rho e}=(\det B_0)^{-e}$ for $B=tB_0$. Matrix multiplication
and inversion preserve the defining conditions. Thus
$\widetilde J_\rho$ is a finite group, and its kernel over $J$ is
the central scalar group $\mu_{d_\rho e}$.

The map
\[
 M\longrightarrow\widetilde J_\rho,
 \qquad m\longmapsto(m,\rho(m))
\]
is a normal embedding. Its matrices satisfy the determinant condition
because $m^e=1$, and normality is exactly the intertwining identity.
This copy of $M$ intersects the scalar kernel trivially. Consequently
\[
 Q_\rho=\widetilde J_\rho/M
\]
is a finite central extension of $J/M=D$. The natural map gives an
isomorphism
\begin{equation}
 \widetilde J_\rho\simeq J\times_DQ_\rho.
 \label{eq-qc-representation-fibre-product}
\end{equation}
Indeed it is injective, and any pair with matching images in $D$ is
obtained by multiplying a representative in $\widetilde J_\rho$ by
an element of the embedded $M$. The matrix coordinate therefore gives
a representation
\[
 \Psi_\rho:J\times_DQ_\rho
        \longrightarrow\operatorname{GL}(V_\rho)
\]
whose restriction to $M\times\{1\}$ is $\rho$.

We next choose a source homomorphism
$R_\rho^0:\Lambda\to Q_\rho$ lifting $q_D$. For the free source,
choose arbitrary lifts of $q_D(x_1)$ and $q_D(x_2)$. For the modular
source choose $j_i\in J\cap T_i$ for $i=1,2$. The orders of $j_1$
and $j_2$ divide two and three, respectively. If $j_i$ has order
$h>1$, an implementing matrix has its $h$th power scalar by Schur's
lemma. Rescaling makes that power the identity. Its determinant then
has order dividing $h$, and hence lies in $\mu_e$. If $j_i=1$, use
the identity matrix. The resulting elements of $Q_\rho$ have orders
dividing two and three, respectively, and define the required
homomorphism from the modular source.

Perform this construction for all the finitely many relevant $J$ and
all their invariant irreducible representations. Take the joint image
of the maps $q_D$ and $R_\rho^0$ in their fibre product over $D$.
Call it $D^\dagger$, and call the resulting source epimorphism
$q^\dagger$. Its kernel over $D$ is a subgroup of a product of central
scalar groups, so $D^\dagger\to D$ is a finite central extension.

We now establish the counting identity used to transport this data.
Fix a subgroup $J\leq E$ mapping onto $D$ with $T_i\cap J$ nonempty for each $i$. Let $\chi:\Lambda\to D$ be
an epimorphism. Suppose $V_i\subset J$ is invariant under conjugation
by $M$ and lies in the fibre over $\chi(x_i)$. For each invariant
$\rho$ suppose $R_\rho:\Lambda\to Q_\rho$ is a homomorphism lifting
$\chi$. Then the number of triples with product one is
\begin{equation}
 \begin{split}
 &\#\{(a_1,a_2,a_3)\in V_1\times V_2\times V_3:
                   a_1a_2a_3=1\}\\
 &\qquad=\frac1{|M|}
  \sum_{\rho\in\operatorname{Irr}(M)^J}\frac1{d_\rho}
  \prod_{i=1}^3
    \left(\sum_{a\in V_i}
       \operatorname{tr}\Psi_\rho(a,R_\rho(x_i))\right).
 \end{split}
 \label{eq-qc-relative-peripheral-count}
\end{equation}
To prove this, put $B_i=\sum_{a\in V_i}a$ in $\mathbb C[J]$.
Each $B_i$ commutes with $\mathbb C[M]$. Let $e_\tau$ be the
primitive central idempotent of $\mathbb C[M]$ belonging to an
irreducible representation $\tau$. Since every term of $B_i$ has
the same image in $D$, multiplication by $B_i$ takes the $\tau$
block to the block obtained by conjugating $\tau$ by that image.
But $e_\tau B_i=e_\tau B_ie_\tau$, by commutation. Hence this
product is zero unless $\chi(x_i)$ fixes $\tau$. The images of
$x_1,x_2$ generate $D$, so only $J$-invariant representations can
contribute to $B_1B_2B_3$.

This product lies in $\mathbb C[M]$, because the three quotient
values multiply to one. The coefficient of the identity in an
element $B\in\mathbb C[M]$ is
\[
 \frac1{|M|}\sum_{\tau\in\operatorname{Irr}(M)}
                  (\dim\tau)\operatorname{tr}\tau(B),
\]
by the regular representation of $M$ \cite[Theorem~4.1.1, p.~61]{EGH}. For an invariant $\rho$, set
\[
 S_{i,\rho}=\sum_{a\in V_i}\Psi_\rho(a,R_\rho(x_i)).
\]
Conjugating by $\rho(m)$ permutes this sum, so Schur's lemma makes
it a scalar matrix, namely
$d_\rho^{-1}\operatorname{tr}(S_{i,\rho})I$.
Since $R_\rho(x_1)R_\rho(x_2)R_\rho(x_3)=1$, multiplication in
the fibre product gives
\[
 \rho(B_1B_2B_3)=S_{1,\rho}S_{2,\rho}S_{3,\rho}.
\]
The three scalar denominators and the two dimension factors in the
regular-character calculation give the factor $1/d_\rho$ in
\eqref{eq-qc-relative-peripheral-count}. This proves the identity.
For the modular source, when $V_1,V_2$ are subsets of the prescribed
conjugacy classes, their elements already satisfy the square and cube
relations. In that case the same triple count is the number of source
homomorphisms with these conditions.

Return now to $q_1^\dagger$ and its specified conjugators $r_i$.
Choose $H_i\in E$ mapping to $\beta(r_i)$ and put
$T_i^1=H_iT_iH_i^{-1}$. For every $J\leq E$ mapping onto $D$,
choose $j_i\in J$ with the same image as $H_i$ in $D$.
Writing $H_i=j_ia_i$ with $a_i\in A$ gives the exact equality
\begin{equation}
 T_i^1\cap J=j_i(T_i\cap J)j_i^{-1}.
 \label{eq-qc-relative-class-intersection}
\end{equation}
Here we use that $T_i$ is an entire $A$-conjugacy class; conjugation
by $a_i$ preserves it, and conjugation by $j_i$ preserves $J$.

For a relevant $J$ and $\rho$, let $r_{i,\rho}$ be the projection
of $r_i$ to $Q_\rho$, and let $R_\rho^1$ be the corresponding
projection of $q_1^\dagger$. The pair $(j_i,r_{i,\rho})$ belongs
to $J\times_DQ_\rho$. It conjugates the old pairs
\[
 (a,R_\rho^0(x_i)),\quad a\in T_i\cap J,
\]
to the new pairs
\[
 (j_iaj_i^{-1},R_\rho^1(x_i)),\quad
       j_iaj_i^{-1}\in T_i^1\cap J.
\]
The trace sums in \eqref{eq-qc-relative-peripheral-count} are therefore
equal term by term. The number of homomorphisms $\Lambda\to J$
with reduction $q_D$ and values in $T_i$ equals the number with
reduction $\beta q_1^\dagger$ and values in $T_i^1$.
If some $T_i\cap J$ is empty, both counts are zero by
\eqref{eq-qc-relative-class-intersection}. If $J$ does not map onto $D$,
both counts are zero because both specified quotient maps are onto.
Thus the equality holds for every subgroup $J\leq E$.

Each homomorphism into $J$ has a unique image subgroup. M\"obius
inversion on the finite subgroup lattice, or induction on subgroup
order, recovers the number of epimorphisms to $E$ from these counts.
The two epimorphism counts agree. The old count is positive because
it contains $q$. Hence a new epimorphism $q_1$ exists. For each $i$,
membership $q_1(x_i)\in T_i^1$ gives an element $a_i'\in A$ such
that
\[
 q_1(x_i)=H_ia_i'X_i(a_i')^{-1}H_i^{-1}.
\]
Taking $C_i=H_ia_i'$ gives the prescribed conjugator image in $D$.
The quotient identity follows on the two generators, proving the lemma.
\end{proof}

\subsection{Nilpotence and compactness}

\begin{proof}[Proof of Theorem~\ref{thm-qc-main-lifting}]
First observe that a continuous map from $\overline\Lambda$ to a
finite group has nilpotent image of $U$. Indeed its kernel on $U$
is an open subgroup containing $R=\bigcap_n\gamma_n(U)$.
Compactness of $U$ and the descending closed family $\gamma_n(U)$
imply that this kernel contains some $\gamma_n(U)$. Conversely,
any finite source homomorphism whose image of $U$ is nilpotent kills
$R$ and factors through $\overline\Lambda$.

Let $q:\Lambda\twoheadrightarrow E$ be a finite quotient. In the
finite group $q(U)$ the lower central series stabilizes. Put
\[
 A=\gamma_\infty(q(U))
       =\bigcap_{n\geq1}\gamma_n(q(U)).
\]
The subgroup $A$ is normal in $E$, and $q(U)/A$ is nilpotent.
Apply Lemma~\ref{lem-qc-finite-peripheral-refinement} to obtain
$q^\dagger:\Lambda\twoheadrightarrow D^\dagger$.
The subgroup $q^\dagger(U)$ is a central extension of $q(U)/A$,
so it is nilpotent as well: a central extension of a group of class
$c$ has class at most $c+1$. It follows that $q^\dagger$ factors
as $\overline q^\dagger\pi$. Define
\[
 q_1^\dagger=\overline q^\dagger\alpha\pi,
 \qquad r_i=\overline q^\dagger(\overline c_i).
\]
This is an epimorphism with the required three conjugacies. The
finite lemma supplies an epimorphism $q_1:\Lambda\to E$ and
conjugators $C_i\in E$ whose images modulo $A$ are the prescribed
images of $\overline c_i$.

We use these finite lifts simultaneously. In the compact space
$\Lambda^3$, impose the following closed conditions on $(c_1,c_2,c_3)$:
\begin{enumerate}
 \item the elements $c_ix_ic_i^{-1}$ have product one;
 \item their first two images generate every finite quotient of $\Lambda$;
 \item the image of each $c_i$ in every finite quotient of
       $\overline\Lambda$ agrees with the image of $\overline c_i$.
\end{enumerate}
For the first condition it is enough to impose its images in finite
quotients. Each finite list of conditions is controlled by one finite
quotient $q:\Lambda\to E$: take the joint image of all source
quotients in the list, including the quotients that factor through
$\overline\Lambda$.

For this joint quotient, $A=\gamma_\infty(q(U))$ maps trivially to
each quotient in the finite list of $\overline\Lambda$, because every finite image of $U/R$ is nilpotent. Thus the conjugators $C_i\in E$ from the finite
lemma have all the prescribed images. Arbitrary lifts of the
$C_i$ to $\Lambda$ satisfy the finite list: their peripheral images
have product one in $E$, generate $E$, and have the prescribed
conjugator values in each quotient in the finite list. The family of closed
conditions therefore has the finite intersection property.
Compactness gives a triple satisfying every condition.

The source presentation now defines a continuous endomorphism
$\Phi$ taking $x_i$ to $c_ix_ic_i^{-1}$. In the modular case the
square and cube relations hold because these are conjugates of the
original generators; the product condition gives the required third
image in both cases. Its image maps onto every finite quotient of
$\Lambda$ by the generation conditions. The image is compact and
therefore closed, so $\Phi$ is surjective.

A finitely generated profinite group is Hopfian, by the theorem
of Ribes--Zalesskii recalled in \cite[\S1, pp.~553--554]{Reid2014}.
Consequently the surjective endomorphism $\Phi$ is an automorphism.

The prescribed conjugator conditions imply
$\pi\Phi(x_i)=\alpha\pi(x_i)$ for the two generators, and therefore
$\pi\Phi=\alpha\pi$. If a selected $\overline c_i=1$, then
$c_i\in R$. Replace $\Phi$ by its composite with conjugation by
$c_i^{-1}$ and replace every conjugator $c_j$ by $c_i^{-1}c_j$.
This leaves their images in the quotient and the quotient automorphism
unchanged and makes the selected conjugator equal to one.
\end{proof}

\subsection{The central quotient criterion}
The same finite refinement identifies the exact intermediate quotient
needed for a closed normal kernel.

\begin{proposition}\label{prop-qc-central-quotient-criterion}
Let $\Lambda$ be either source group of Theorem~\ref{thm-qc-main-lifting},
let $N$ be a closed normal subgroup, and put
\[
 C=\overline{[N,\Lambda]},\qquad
 \Lambda_c=\Lambda/C,\qquad \Lambda_0=\Lambda/N.
\]
Fix a positive peripheral automorphism $\alpha_0$ of $\Lambda_0$
and specified conjugators $\bar c_i\in\Lambda_0$.
There is an automorphism $\Phi$ of $\Lambda$ lifting $\alpha_0$
with conjugators mapping to these $\bar c_i$ if and only if there is
a positive peripheral automorphism $\alpha_c$ of $\Lambda_c$
lifting $\alpha_0$ with conjugators mapping to the same $\bar c_i$.
One specified identity conjugator in $\Lambda_0$ can be made the
identity in $\Lambda$.
\end{proposition}
\begin{proof}
For the forward implication, the equality
$\pi\Phi=\alpha_0\pi$ implies $\Phi(N)=N$, since both
$\Phi$ and $\alpha_0$ are automorphisms. Hence $\Phi(C)=C$,
and $\Phi$ and its conjugators descend to $\Lambda_c$.

For the converse, take a finite quotient $q:\Lambda\twoheadrightarrow E$,
put $A=q(N)$ and $D=E/A$, and apply
Lemma~\ref{lem-qc-finite-peripheral-refinement}. Its auxiliary
epimorphism $q^\dagger:\Lambda\twoheadrightarrow D^\dagger$
sends $N$ into the central kernel of $D^\dagger\to D$.
It therefore kills $C$ and factors through an epimorphism
$\bar q^\dagger:\Lambda_c\twoheadrightarrow D^\dagger$.
Composing with $\alpha_c$ and applying $\bar q^\dagger$ to its
three conjugators gives the epimorphism and conjugators required by
the finite-refinement lemma. That lemma produces an epimorphism
$q_1:\Lambda\twoheadrightarrow E$ with the specified conjugator
images modulo $A$.

Impose in the compact space $\Lambda^3$ the product-one relation,
generation in every finite quotient, and the prescribed conjugator
images in every finite quotient of $\Lambda_0$. A finite list is
controlled by one joint finite quotient $E$. For every quotient in
that list factoring through $\Lambda_0$, the image of $A=q(N)$ is
trivial. The finite epimorphism just constructed thus satisfies the
entire list. Compactness gives a triple satisfying all conditions.
The presentation of $\Lambda$ gives an endomorphism $\Phi$;
generation makes it surjective, and Hopficity
\cite[\S1, pp.~553--554]{Reid2014} makes it an automorphism.
The quotient images give $\pi\Phi=\alpha_0\pi$.
For a selected $\bar c_i=1$, the chosen lift $c_i$ belongs to $N$.
Composing with $\operatorname{Int}(c_i^{-1})$ replaces every
conjugator $c_j$ by $c_i^{-1}c_j$, preserves their quotient images,
and makes the selected conjugator the identity.
\end{proof}

\begin{corollary}[Prosolvable peripheral lifting]\label{cor-qc-prosolvable-lifting}
Let $\Lambda,U,x_i$ be as in Theorem~\ref{thm-qc-main-lifting}.
Put $U^{(0)}=U$, $U^{(n+1)}=\overline{[U^{(n)},U^{(n)}]}$,
$R_s=\bigcap_{n\ge0}U^{(n)}$, and $\pi_s:\Lambda\to\Lambda/R_s$.
Every continuous automorphism $\alpha_s$ of $\Lambda/R_s$ with
specified conjugators
$\alpha_s(\pi_s(x_i))=\bar c_i\pi_s(x_i)\bar c_i^{-1}$
lifts to an automorphism $\Phi$ of $\Lambda$ and elements $c_i$ with
\[
 \pi_s\Phi=\alpha_s\pi_s,\qquad
 \pi_s(c_i)=\bar c_i,\qquad \Phi(x_i)=c_ix_ic_i^{-1}.
\]
One specified identity conjugator can be lifted as the identity.
\end{corollary}
\begin{proof}
For every finite quotient $q:\Lambda\to E$, compactness of the
descending closed derived terms gives
$q(R_s)=\bigcap_n q(U)^{(n)}$. The finite derived series stabilizes
at a perfect subgroup. Consequently
$q(\overline{[R_s,R_s]})=[q(R_s),q(R_s)]=q(R_s)$
for every such quotient. Closed subgroups are separated by finite
quotients, so $\overline{[R_s,R_s]}=R_s$.
Since $R_s$ is normal in $\Lambda$, this gives
$\overline{[R_s,\Lambda]}=R_s$.
The two quotients $\Lambda_c$ and $\Lambda_0$ of
Proposition~\ref{prop-qc-central-quotient-criterion}, with $N=R_s$,
are therefore the identical quotient $\Lambda/R_s$.
Take $\alpha_c=\alpha_s$ and the same three conjugators.
The proposition gives all the asserted conclusions.

This quotient has the stated prosolvable meaning: every finite
homomorphism from $U$ to a solvable group kills a derived term
and hence $R_s$. Conversely an element outside $R_s$ survives in
some $U/U^{(n)}$ and then in a finite quotient of that solvable
profinite group. Thus $R_s$ is exactly the intersection of the
kernels of all finite solvable quotients of $U$.
\end{proof}

\section{Quadratic characters from a finite cover}
\label{sec-qc-quadratic-beta-characters}

The quadratic construction uses a cover of degree thirty-six of the
three-punctured sphere. Its homology separates the cubic character pair
from the other sixth-root characters. An involution on that pair lifts
through every finite central extension, which is the additional fact
needed to pass from the finite homology calculation to a full peripheral
automorphism.

Use the modular marking
\[
 \Gamma=\widehat{C_2*C_3}=\langle s,r\mid s^2=r^3=1\rangle,
 \qquad \tau=sr,
 \qquad F=\ker(\Gamma\to S_3),
\]
where the quotient sends $s$ to $(12)$ and $r$ to $(123)$.
Put $x=\tau^{-2}$, $y=sxs$, and $z=(xy)^{-1}$.

\begin{lemma}[The modular marking]\label{lem-qc-modular-marking}
The group $F$ is free profinite on $x,y$. Conjugation by $s$
interchanges $x,y$, and conjugation by $r$ cyclically permutes $x,y,z$.
\end{lemma}
\begin{proof}
In the discrete free product, use the six coset representatives
$1,r,r^2,s,sr,sr^2$ for the kernel of the quotient to $S_3$.
For a representative $t$ and a letter $a\in\{s,r\}$, the kernel
generator is $ta\overline{ta}^{-1}$, where the bar chooses the
representative of its image in $S_3$. After using $s^2=r^3=1$,
the rewriting table is
\[
\begin{array}{c|rrrrrr}
t&1&r&r^2&s&sr&sr^2\\\hline
a=s&1&y^{-1}&x&1&x^{-1}&y\\
a=r&1&1&1&1&1&1
\end{array}
\]
Rewriting the relators $s^2,r^3$ identifies the displayed inverse
pairs and imposes no relation on $x,y$. Thus the discrete kernel
is free on these two elements. Its full profinite topology is
induced from the free product: every finite-index normal subgroup
of the kernel contains its core in the whole group, which still
has finite index. Passing to completions gives the asserted basis
of $F$. Finally the reduced words
\[
x=r^{-1}sr^{-1}s,\qquad y=sr^{-1}sr^{-1},\qquad
z=rsr^{-1}sr
\]
give $sxs=y$, $sys=x$, $rxr^{-1}=y$, $ryr^{-1}=z$, and
$rzr^{-1}=x$ by direct multiplication.
\end{proof}

\begin{corollary}[Lifting a specified pro-prime pair]\label{cor-qc-pro-prime-pair}
Let $\ell\ge5$ be prime and let $F^{(\ell)}$ be the free pro-$\ell$
quotient of $F$ with the images of the marked generators $x,y$.
Let $f_\ell\in F^{(\ell)\prime}$ satisfy the two cycle equations
of Definition~\ref{def-qc-groups} at multiplier one, and assume
that $x\mapsto x$, $y\mapsto f_\ell^{-1}yf_\ell$ is an automorphism
of $F^{(\ell)}$. There is $g=(1,f)\in\GT_{0,1}$ whose image of $f$
in $F^{(\ell)}$ is exactly $f_\ell$. The outer class of $\phi_g$
centralizes the action of $\Gamma/F=S_3$ on $F$.
\end{corollary}
\begin{proof}
For every prime $p$, put $R_p=\ker(F\to F^{(p)})$ and
$\Gamma_p=\Gamma/R_p$. The subgroup $R_p$ is characteristic in $F$
and normal in $\Gamma$. Write $R_{\rm nil}=\bigcap_n\gamma_n(F)$.
There is a natural isomorphism
\[
 F/R_{\rm nil}\ \xrightarrow{\ \sim\ }\prod_p F^{(p)}.
\]
Its kernel is trivial because finite nilpotent groups are products
of their Sylow subgroups. For finitely many finite $p$-group
quotients at different primes, the joint image is their full
product: powers with exponents chosen modulo the coprime group
orders isolate each factor. Compactness gives surjectivity onto
the displayed product. It follows that the map
\[
 \Gamma/R_{\rm nil}\longrightarrow
 \left\{(e_p)_p\in\prod_p \Gamma_p:
       \text{all }e_p\text{ have the same image in }S_3\right\}
\]
is an isomorphism. Indeed its kernel is trivial by the first
isomorphism; choose a lift in $\Gamma$ of the common permutation
and then correct all its components by an element of $F/R_{\rm nil}$
to prove surjectivity.

Consider the assignments from the modular source to $\Gamma_\ell$ given by
$\Psi_\ell(s)=sf_\ell$ and $\Psi_\ell(r)=f_\ell^{-1}r$.
The cycle equations give the square and cube relations and their
product is $\tau$, so they define a homomorphism $\Gamma\to \Gamma_\ell$.
On $F$ this is the given pro-$\ell$ automorphism composed with
$F\to F^{(\ell)}$. It therefore kills $R_\ell$ and descends
to an endomorphism of $\Gamma_\ell$. Its restriction to $F^{(\ell)}$
is the given automorphism, and the quotient on $S_3$ is the identity, so
$\Psi_\ell$ is an automorphism. Its images of $s$ and $r$ are
conjugate to $s$ and $r$ by elements of $F^{(\ell)}$.
To verify this last assertion, pass to any finite quotient of
$F^{(\ell)}\langle s\rangle$, respectively
$F^{(\ell)}\langle r\rangle$. The two cyclic subgroups are
complements to the normal $\ell$-group $P$. Their conjugacy by
$P$ follows by induction on $|P|$ from the abelian-kernel case
\cite[Theorem~24.1(b), pp.~81--82]{Lassueur}.
For $P\ne1$, its centre $Z$ is nontrivial and normal in the
extension. Induction in the quotient by $Z$ first makes the two
complements equal modulo $Z$ by a conjugation from $P$.
Both then lie in $ZH$, where $H$ is one complement, and
the cited abelian-kernel case conjugates them in $ZH$.
Writing that conjugator as $zh$ with $z\in Z$ and $h\in H$
removes the factor $h$, which normalizes $H$, so the conjugation
can be made by $z\in P$. The common quotient generator fixes
the image of the chosen generator.
A degenerate quotient has both peripheral images
equal to one. Joint finite quotients and compactness of
$F^{(\ell)}$ give the required full conjugators.
The hypothesis $\ell\ge5$ ensures coprimality for both orders
two and three. The third conjugator is the identity since
$\Psi_\ell(\tau)=\tau$.

Use $\Psi_\ell$ in the $\ell$-component and the identity in
every other component of the displayed fibre product.
This gives an automorphism of $\Gamma/R_{\rm nil}$ with pure
conjugators supported in the $\ell$-component and with identity
cusp conjugator. Theorem~\ref{thm-qc-main-lifting}, applied with
$U=F$, lifts it to an automorphism $\Phi$ of $\Gamma$ fixing $\tau$.
Write $\Phi(s)=sf$, so $\Phi(r)=f^{-1}r$ and $f\in F$.
Its image in $F^{(\ell)}$ is exactly $f_\ell$ and its image
in every $F^{(p)}$ with $p\ne\ell$ is the identity.
All coordinates of $f^{\rm ab}$ therefore vanish under
$F^{\rm ab}\simeq\widehat{\mathbf Z}^{\,2}
 =\prod_p\mathbf Z_p^{\,2}$, so $f\in F'$.
The restriction is already the asserted normalized full gentle pair.
Finally the resulting modular automorphism
$\Psi$ induces the identity on $S_3$. For $\gamma\in\Gamma$,
$\Psi(\gamma)\gamma^{-1}\in F$, and
\[
 \phi_g\operatorname{Int}(\gamma)\phi_g^{-1}
       =\operatorname{Int}(\Psi(\gamma))
\]
on $F$. Their classes in $\operatorname{Out}(F)$ therefore agree,
which proves the centralizing assertion.
\end{proof}

For the cover construction put
\[
 U_6=\overline{F'F^6},\qquad
 C=F/U_6\simeq(\mathbb Z/6\mathbb Z)^2,
 \qquad \Gamma_6=\Gamma/U_6.
\]
Here $F'$ denotes the closed commutator subgroup and $F^6$ the closed
subgroup generated by sixth powers. The group $\Gamma_6$ has order
$216$ and abelianization $C_6$: the inclusion $U_6\subset\Gamma'$
follows because $x,y$ have order dividing three in $\Gamma^{\mathrm{ab}}$.

\subsection{The homology of the cover}

For a prime $p\geq5$, write
\[
 M_p=U_6/\overline{U_6'U_6^p}=H_1(U_6,\mathbb F_p).
\]
It is a $37$-dimensional $\mathbb F_p$-representation of $\Gamma_6$.
To see its restriction to $C$, use the cellular chain complex of the
degree-thirty-six cover of the two-loop graph. Over a field containing
the sixth roots of unity it is
\[
 0\longrightarrow H_1(U_6)\longrightarrow k[C]^2
   \xrightarrow{\ (X-1,\,Y-1)\ }k[C]
   \longrightarrow k\longrightarrow0.
\]
Consequently the trivial character occurs twice, and each nontrivial
character of $C$ occurs exactly once. At a character $(a,b)\ne(1,1)$,
the commutator $[x,y]$ gives a nonzero vector in this one-dimensional
space: its two edge coordinates are, up to the chosen commutator sign,
$(1-b,a-1)$.

Suppose now that $p\equiv5\pmod{12}$, and let
$\omega\in\mathbb F_{p^2}$ be a primitive cube root. The two
characters
\[
 \chi=(\omega,\omega),\qquad
 \chi^{-1}=(\omega^2,\omega^2)
\]
give a two-dimensional $\mathbb F_p$-summand $V_p\subset M_p$.
It is stable under $\Gamma_6$: both characters are fixed by the
permutations of $x,y,z$, and they are interchanged by Frobenius.
Let $W_p$ be its complementary sum of character spaces, so
$M_p=V_p\oplus W_p$.

On the $\chi$ line, conjugation by $s$ acts by $-1$, while
conjugation by $r$ acts by $\omega$. Indeed
\[
 s[x,y]s^{-1}=[y,x],\qquad
 r[x,y]r^{-1}=[y,(xy)^{-1}],
\]
and the second commutator has coefficient $(XY)^{-1}$ times that
of $[x,y]$ in the metabelian commutator module. Its value at
$(\omega,\omega)$ is $\omega$. Thus the eigenvalues of $s,r,\tau$
on this line are $-1,\omega,-\omega$, respectively; none is one.
The conjugate eigenvalues occur on the $\chi^{-1}$ line.

\begin{example}[The prime five]\label{ex-qc-prime-five}
Take $\mathbb F_{25}=\mathbb F_5[\omega]/(\omega^2+\omega+1)$.
On the basis $1,\omega$ of $V_5$, the modular generators act by
\[
 s=-I_2,\qquad
 r=\begin{pmatrix}0&4\\1&4\end{pmatrix},\qquad \tau=-r.
\]
The relation $r^2+r+I_2=0$ gives $r^3=I_2$. Moreover
$\det(1-s)=4$, $\det(1-r)=3$, and $\det(1-\tau)=1$ in $\mathbb F_5$.
These three nonzero determinants give the unique peripheral corrections
used in Lemma~\ref{lem-qc-sign-central-extensions}. Frobenius sends
$\omega$ to $\omega^5=\omega^2$. The norm-one subgroup of
$\mathbb F_{25}^{\times}$ has order six, and its cubic power is
the sign used in Theorem~\ref{thm-qc-main-quadratic}.
\end{example}

\begin{lemma}\label{lem-qc-cover-sign-homology}
Let $\mathcal P$ be a finite set of primes congruent to five modulo
twelve, and let
\[
 Q=\Gamma\Big/
       \bigcap_{p\in\mathcal P}\overline{U_6'U_6^p}.
\]
Then $Q$ fits into a split exact sequence
\[
 1\longrightarrow\prod_{p\in\mathcal P}M_p
   \longrightarrow Q\longrightarrow\Gamma_6\longrightarrow1,
\]
and $Q^{\mathrm{ab}}=C_6$. Choose a complement to its kernel.
For $p\in\mathcal P$, let $\alpha_p$ act as $-1$ on $V_p$, and
as the identity on $W_p$, on all $M_q$ with $q\ne p$, and on this
complement. Then $\alpha_p$ is an involutive automorphism of $Q$.
It acts trivially on $H_2(Q,\mathbb Z)$.
\end{lemma}

\begin{proof}
The simultaneous elementary abelian quotients of $U_6$ have product
image because their orders are pairwise coprime. Their kernel is the
displayed intersection, proving the exact sequence. The kernel order
is coprime to $216$, so the extension splits by the coprime splitting
theorem \cite[Theorem~24.1, pp.~81--82]{Lassueur}. The summand $V_p$ is invariant, hence its sign commutes with
the complement action and defines the asserted automorphism.
The source epimorphism gives a surjection $C_6=\Gamma^{\mathrm{ab}}
\to Q^{\mathrm{ab}}$, and the quotient to $\Gamma_6$ gives the
inverse lower bound, proving equality.

For a prime $\ell\notin\mathcal P$, the positive homology of the
kernel with $\mathbb Z_\ell$ coefficients vanishes by averaging,
so $H_2(Q,\mathbb Z)_\ell$ is identified with
$H_2(\Gamma_6,\mathbb Z)_\ell$. For $q\in\mathcal P$, remove
all other primary factors first. Since the quotient by $M_q$ has
order prime to $q$, the homology spectral sequence \cite[6.8.2, p.~195]{Weibel} collapses to
\[
 H_2(Q,\mathbb Z)_q
      \simeq\bigl(H_2(M_q,\mathbb Z)\bigr)_{\Gamma_6}
      \simeq\bigl(\textstyle\bigwedge^2M_q\bigr)_{\Gamma_6}.
\]
Here the Schur multiplier of an abelian group is its exterior square
\cite[equation~(4), p.~2]{Prasad};
the averaging contraction gives the spectral-sequence collapse.
The automorphism $\alpha_p$ is the identity on all terms with
$q\ne p$. For $q=p$, decompose
\[
 \bigwedge^2M_p=
   \bigwedge^2V_p\ \oplus\ (V_p\otimes W_p)\ \oplus\ \bigwedge^2W_p.
\]
It acts by $+1$ on the two exterior-square summands and by $-1$ on
the middle summand. That middle summand has zero $C$-coinvariants:
after adjoining the sixth roots, its character could be trivial
only if $W_p$ contained $\chi$ or $\chi^{-1}$, and both are in
$V_p$. Since $|C|=36$ is invertible modulo $p$, invariants and
coinvariants are exact and give the same vanishing. The middle
summand therefore contributes nothing after taking $\Gamma_6$
coinvariants. This proves the assertion about $H_2$.
\end{proof}

\subsection{Lifting the sign through central extensions}

\begin{lemma}\label{lem-qc-sign-central-extensions}
Let $Q$ and $\alpha_p$ be as in
Lemma~\ref{lem-qc-cover-sign-homology}, and let $q:\Gamma\to Q$ be the
natural quotient. Every finite central extension
\[
 1\longrightarrow Z\longrightarrow D\longrightarrow Q
       \longrightarrow1
\]
admits an involutive automorphism $\widetilde\alpha_p$ which lifts
$\alpha_p$ and fixes $Z$ pointwise.
For each $t\in\{s,r,\tau\}$, choose $b_t\in V_p$ such that
\[
 \alpha_p(q(t))=b_tq(t)b_t^{-1}.
\]
Such an element exists. For every lift $\widetilde t\in D$ of
$q(t)$, there is a lift $\widetilde b_t\in D$ of $b_t$ with
\[
 \widetilde\alpha_p(\widetilde t)
      =\widetilde b_t\widetilde t\widetilde b_t^{-1}.
\]
The same assertions hold with $\tau^{-1}$ as the third peripheral.
\end{lemma}

\begin{proof}
Write $Z=Z_p\times Z_{p'}$. First quotient by $Z_{p'}$.
The universal coefficient exact sequence for trivial coefficients
\cite[Theorem~2, pp.~1--2]{Prasad} is
\[
 0\longrightarrow
 \operatorname{Ext}^1_{\mathbb Z}(Q^{\mathrm{ab}},Z_p)
 \longrightarrow H^2(Q,Z_p)
 \longrightarrow\operatorname{Hom}(H_2(Q,\mathbb Z),Z_p)
 \longrightarrow0.
\]
The first term is zero because $Q^{\mathrm{ab}}=C_6$ and $p\geq5$.
Lemma~\ref{lem-qc-cover-sign-homology} therefore shows that
$\alpha_p$ fixes every class in $H^2(Q,Z_p)$. It lifts to the
given central extension with identity action on its kernel.
Such a lift is unique: two lifts differ by a homomorphism
$Q\to Z_p$, and $\operatorname{Hom}(C_6,Z_p)=0$.
Its square is consequently the identity.

For the $Z_{p'}$ extension, put $Q_0=Q/M_p$. Its order is prime to
$p$. Positive cohomology of the normal $p$-group $M_p$ with
coefficients in $Z_{p'}$ vanishes by averaging, so inflation gives
\[
 H^2(Q_0,Z_{p'})\xrightarrow{\ \sim\ }H^2(Q,Z_{p'}).
\]
The extension is therefore a pullback $Q\times_{Q_0}D_0$ of a
central extension of $Q_0$. Since $\alpha_p$ is the identity on
$Q_0$, the map $(a,d)\mapsto(\alpha_p(a),d)$ is an involutive
lift fixing $Z_{p'}$. Combining the two primary extensions over
$Q$ gives the required involution of $D$.

To construct $b_t$, use the chosen semidirect-product coordinates
of $Q$. The difference between $\alpha_p(q(t))$ and $q(t)$ lies
in $V_p$ and is minus twice the $V_p$-coordinate of $q(t)$.
Conjugation by $b\in V_p$ changes that coordinate by $(1-t)b$.
The operators $1-s,1-r,1-\tau$ are invertible on $V_p$ by the
eigenvalues $-1,\omega,-\omega$ and their Frobenius conjugates, so each equation has a unique solution.

Choose a lift $\widetilde b_t$ whose image in the pullback
$Q\times_{Q_0}D_0$ is $(b_t,1)$. Comparing the two lifts of
$\alpha_p(q(t))$ gives
\[
 \widetilde\alpha_p(\widetilde t)
   =\widetilde b_t\widetilde t\widetilde b_t^{-1}z
       \qquad(z\in Z).
\]
Its image in the $Z_{p'}$ extension shows that $z\in Z_p$.
Furthermore $\widetilde\alpha_p(\widetilde b_t)\widetilde b_t$
lies in the central kernel, because its image in $Q$ is $-b_t+b_t=0$.
Applying $\widetilde\alpha_p$ to the displayed equation and using
its involutivity and its identity action on $Z$ yields
$\widetilde t=\widetilde t z^2$. Squaring is injective on the
finite $p$-group $Z_p$, so $z=1$. The assertion for the inverse
peripheral follows by inversion.
\end{proof}

\begin{theorem}[Full lifts of the finite signs]
\label{thm-qc-quadratic-sign-lifts}
For every finite set $\mathcal P$ of primes congruent to five modulo
twelve and each $p\in\mathcal P$, there is a full multiplier-one
gentle element whose action on the sixth-root homology characters
modulo each $q\in\mathcal P$ is $-1$ on
$(\omega,\omega),(\omega^2,\omega^2)$ when $q=p$, and is the
identity on all other nontrivial characters.
One may at the same time prescribe identity conjugator values in
any fixed finite quotient of $\Gamma$ of order divisible only by
two and three. The same conclusion holds for a finite quotient $T$ of
$F$ of such order: the three modular peripheral conjugators can be
chosen in $F$ with identity image in $T$.
\end{theorem}

\begin{proof}
Use the finite quotient $Q$ of Lemma~\ref{lem-qc-cover-sign-homology}. Consider any finite quotient
$E$ of $\Gamma$ equipped with its quotient to $Q$, and put
$A=\ker(E\to Q)$. Lemma~\ref{lem-qc-finite-peripheral-refinement}
constructs a finite central extension $D^\dagger\to Q$ and a
source epimorphism $q^\dagger$. Apply
Lemma~\ref{lem-qc-sign-central-extensions} to obtain
$\widetilde\alpha_p$ and three peripheral conjugators over the
fixed $b_s,b_r,b_{\tau^{-1}}\in V_p$. Postcomposing $q^\dagger$
with this automorphism gives the new epimorphism and conjugators
required by the finite-refinement lemma. It supplies an epimorphism
to $E$ with the prescribed conjugator images in $Q$.

Now impose the peripheral product relation, generation in all finite
quotients of $\Gamma$, and the three prescribed conjugator values in
$Q$. Apply the closed conditions and finite intersection argument of
Theorem~\ref{thm-qc-main-lifting}: every finite
list is controlled by one joint quotient $E$ as just considered.
We obtain a full peripheral automorphism $\Phi$ of $\Gamma$
inducing $\alpha_p$ on $Q$.

An inner correction by the third full conjugator makes $\Phi(\tau)=\tau$.
That conjugator has image in $V_p$, so this correction acts trivially
on every $M_q$ and on $\Gamma_6$; it preserves all the homology
actions under discussion. Since the resulting automorphism is the
identity modulo $U_6$, write
\[
 \Phi(s)=sf,\qquad \Phi(r)=f^{-1}r,
       \qquad f\in U_6.
\]
The square relation says that conjugation by $s$ takes $f$ to $f^{-1}$.
Thus its image in $F^{\mathrm{ab}}$ has the form $(a,-a)$, with
$a\in6\widehat{\mathbb Z}$. Composing with conjugation by $x^a$
replaces $f$ by $y^af x^{-a}$, whose abelianization is zero.
This correction still fixes $\tau$. It acts trivially on every
$M_q$ because the deck image of $x^a$ in $C$ is the identity.
We have therefore reached $f\in F'$. The relations
$(sf)^2=(f^{-1}r)^3=1$ are exactly the normalized multiplier-one
two- and three-cycle equations. The restriction to $F$ is
\[
 x\longmapsto x,\qquad y\longmapsto f^{-1}yf,
\]
and gives the required gentle element.

First prove the final assertion for a quotient $T$ of $\Gamma$.
Choose a positive integer $m$ divisible by
six and by the exponent of $T$, with no prime factors other than two
and three. Replace $U_6$ by $U_m=\overline{F'F^m}$ in the finite
construction. The deck group is now $(\mathbb Z/m\mathbb Z)^2$,
the base has order $6m^2$, and its homology still has multiplicity
one at every nontrivial character. Thus the same two cubic character
spaces define $V_p$. The proofs of Lemmas~\ref{lem-qc-cover-sign-homology}
and~\ref{lem-qc-sign-central-extensions} apply: $6m^2$ is prime to
every $q\in\mathcal P$, and the inverse of each cubic character
is again in $V_p$, so the mixed exterior-square term has no deck
coinvariants. Take the joint image of this quotient and $T$.
Its normal kernel is still the full product of the $M_q$, because
the common quotient with $T$ kills this kernel of coprime order.
The new base is a group of order divisible only by two and three,
and its action on the homology factors through $\Gamma/U_m$.
Choose the $b_t$ in $V_p$, so their images in $T$ are the identity.
The first inner normalization has trivial image in $T$. The second
uses $a\in m\widehat{\mathbb Z}$, so $x^a$ also has trivial image
in $T$. Both therefore preserve the identity frame values.
To compare this construction with the cover in the statement, use
$U_m\subset U_6$ and the inclusion-induced homology map. For every
$q\in\mathcal P$, the finite quotient $U_6/U_m$ has order
$(m/6)^2$, which is prime to $q$. The homology spectral sequence
\cite[6.8.2, p.~195]{Weibel} and the coprime vanishing
\cite[Proposition~6.1.10, p.~163]{Weibel} give the natural isomorphism
\[
 H_1(U_m,\mathbb F_q)_{U_6/U_m}
       \xrightarrow{\ \sim\ }H_1(U_6,\mathbb F_q).
\]
Both groups are preserved by the normalized automorphism. The displayed
map is equivariant for that automorphism and for $F/U_6$.
On deck-character summands it keeps precisely the characters that
factor through $F/U_6$, including both cubic characters. Thus the
signs just constructed have exactly the asserted actions on
$H_1(U_6,\mathbb F_q)$.

Now let $T$ be a quotient of $F$, with kernel $K$. The subgroup $F$
is normal of index six in $\Gamma$, and $K$ is normal in $F$.
Put $L=\bigcap_{t\in\Gamma/F}tKt^{-1}$. It is normal and open
in $\Gamma$. The map
\[
 F/L\longrightarrow\prod_{t\in\Gamma/F}F/K,\qquad
 fL\longmapsto(t^{-1}ftK)_t
\]
is an injective homomorphism. Thus $F/L$ and $\Gamma/L$ have order
divisible only by two and three. Apply the proved $\Gamma$-quotient
case to $\Gamma/L$. The chosen conjugators then lie in $L\subset K$
and have identity image in $T$, as asserted.
\end{proof}

\subsection{The alternating form and the norm-one relation}

We record the finite-cover argument which supplies the norm-one
condition. It uses only positive peripheral preservation.

\begin{lemma}\label{lem-qc-cover-unitarity}
Let $\phi$ be a continuous automorphism of $F$ inducing the identity
on $F^{\mathrm{ab}}$ and preserving the three positive peripheral
classes. On a nontrivial sixth-root character $(a,b)$ with
\[
 a\ne1,\qquad b\ne1,\qquad ab\ne1,
\]
let $B_\phi(a,b)$ be the scalar by which it acts on the corresponding
one-dimensional summand of $H_1(U_6,\overline{\mathbb F}_p)$,
where $p\geq5$. Then
\[
 B_\phi(a,b)B_\phi(a^{-1},b^{-1})=1.
\]
\end{lemma}

\begin{proof}
The degree-thirty-six cover of the three-punctured sphere has six
boundary components over each of its three boundaries, since the
three deck elements $X,Y,XY$ have order six. It has eighteen
boundaries. Euler characteristic gives genus ten. Its profinite
fundamental group is $U_6$, and it has a surface presentation
\[
 \prod_{j=1}^{10}[a_j,b_j]\prod_{i=1}^{18}c_i=1,
\]
where the $c_i$ are positively oriented boundary elements.
Let $H=H_1(U_6,\mathbb F_p)$ and let $R$ be the span of the
boundary classes. It has dimension seventeen, their only relation
being $\sum_i[c_i]=0$.

The alternating form on $H/R$ can be seen directly in the class-two,
exponent-$p$ quotient of $U_6$. Write this quotient in logarithmic
coordinates, which are valid because $p$ is odd, and project its
degree-two commutators from $\bigwedge^2H$ to
$\bigwedge^2(H/R)$. The boundary relation gives the nondegenerate
bivector
\[
 \Omega=\sum_{j=1}^{10}[a_j]\wedge[b_j].
\]
An automorphism preserving the positive boundary conjugacy classes
permutes the $c_i$ up to conjugation. Conjugating a boundary element
changes its degree-two coordinate by a wedge involving its boundary
class, which is zero after this projection. The boundary factors'
pairwise multiplication terms are zero there for the same reason.
Applying the automorphism to the displayed surface relation therefore
gives $(\bigwedge^2\phi)\Omega=\Omega$. This is precisely preservation
of the associated nondegenerate alternating form on $H/R$.

The automorphism $\phi$ preserves $U_6$ and its positive boundary
classes, possibly permuting the components over each original
boundary. It commutes with the deck group on homology, because it
induces the identity on $F/U_6$. The boundary representation over
each original boundary is induced from the corresponding cyclic
deck subgroup. Thus a character $(a,b)$ occurs in $R$ only when
$a=1$, $b=1$, or $ab=1$; conversely each nontrivial character with
one of these equalities occurs there. The trivial representation
occurs twice in $R$. This also accounts for its dimension seventeen.

The two one-dimensional spaces at $(a,b)$ and $(a^{-1},b^{-1})$
in the statement consequently survive in $H/R$ and pair perfectly.
Deck invariance of the form pairs a character only with its inverse.
Preservation of the form forces the product of the two scalar actions
to be one, as asserted.
\end{proof}

\subsection{The quadratic characters and their independence}

Let $\mathcal R=\widehat{\mathbb Z}[[\widehat{\mathbb Z}^{\,2}]]$
be the completed group ring, the inverse limit of the finite rings
$(\mathbb Z/n\mathbb Z)[\widehat{\mathbb Z}^{\,2}/K]$ over positive
integers $n$ and open subgroups $K$. Write $X,Y$ for the images of
the two abelian generators. The module $F'/F''$ is free of rank one
over $\mathcal R$, with generator $c=[x,y]$
\cite[\S2.3, p.~101]{Furusho2003}.
For $g$ in the gentle group, define $\mathcal A_g\in\mathcal R$ by
$\phi_g(c)=\mathcal A_g c$ in additive module notation. The action is semilinear
for $X\mapsto X^{\lambda_g},Y\mapsto Y^{\lambda_g}$.
Reduction of coefficients modulo $p$, followed by the deck quotient
$(\mathbb Z/6)^2$ and its character $(a,b)$, is the precise evaluation
map $\mathcal R\to\mathbb F_{p^2}$ used here.
The normalization of \cite[\S2.3, p.~101]{Furusho2003} is
\[
 \mathcal A_g(X,Y)=S_{\lambda_g}(X)S_{\lambda_g}(Y)B_g(X,Y),
 \qquad S_a(T)=\frac{T^a-1}{T-1}.
\]
The divided power is the continuous geometric sum. At each sixth-root
pair used here we define $B_g(a,b)$ by the displayed quotient of
$\mathcal A_g(a,b)$ by $S_{\lambda_g}(a)S_{\lambda_g}(b)$. Its denominator
is nonzero: the roots $a,b$ differ from one, and raising them to the
unit power $\lambda_g$ preserves their order. At multiplier one the
two geometric sums are one. The nonzero image of $c$ in each
nontrivial deck-character line then shows that $B_g$ is exactly the
homology scalar of Lemma~\ref{lem-qc-cover-unitarity}. Its identity
$S_{ab}(T)=S_a(T)S_b(T^a)$, together with composition of the
actions, gives
\begin{equation}
 B_{gh}(X,Y)=B_g(X,Y)
                  B_h(X^{\lambda_g},Y^{\lambda_g}).
 \label{eq-qc-beta-crossed-law}
\end{equation}
For pentagon elements, Ihara's beta factorization gives
\begin{equation}
 B_g(a,b)B_g(ab,c)=B_g(b,c)B_g(a,bc).
 \label{eq-qc-beta-associativity}
\end{equation}
We use here its full profinite scope, as recalled in
\cite[\S2.3, p.~101]{Furusho2003}, where Ihara's Proposition~1.6.1 is stated with this scope.

\begin{proof}[Proof of Theorem~\ref{thm-qc-main-quadratic}]
Fix $p$ and a primitive cube root $\omega\in\mathbb F_{p^2}$.
All the following values mean reduction modulo $p$ of the continuous
sixth-root evaluations. Put
\[
 E_p(g)=
 \frac{B_g(\omega,\omega)B_g(\omega^2,-1)}
      {B_g(\omega,-1)B_g(\omega,-\omega)}
        \in\mathbb F_{p^2}^{\times}.
\]
Every denominator is nonzero because these coefficients describe
invertible semilinear actions on the one-dimensional character spaces.
Equation~\eqref{eq-qc-beta-crossed-law} gives
\[
 E_p(gh)=E_p(g)\,\sigma_{\lambda_g}(E_p(h)),
\]
where $\sigma_\lambda$ is the identity if $\lambda\equiv1\pmod3$
and Frobenius if $\lambda\equiv-1\pmod3$. Indeed every multiplier
is odd, so it fixes $-1$ and either fixes or interchanges the two
cube roots. Equation~\eqref{eq-qc-beta-associativity}, with
$(a,b,c)=(\omega,\omega,-1)$, gives $E_p(g)=1$ for every pentagon
element.

All four character pairs in the definition satisfy the nonboundary
conditions of Lemma~\ref{lem-qc-cover-unitarity}. For multiplier one,
that lemma says $E_p(g)E_p(g)^p=1$, since Frobenius is simultaneous
inversion on these sixth roots. For an arbitrary $g$, choose a Galois
element $h$ with the same multiplier and write $g=uh$, where
$\lambda_u=1$. The crossed law and $E_p(h)=1$ give $E_p(g)=E_p(u)$.
Thus every $E_p(g)$ lies in the norm-one subgroup, of order $p+1$.
Define
\[
 (-1)^{\vartheta_p(g)}=E_p(g)^{(p+1)/2}.
\]
This is a sign. Frobenius acts by inversion on the norm-one subgroup,
which fixes its quadratic sign, so the crossed law makes
$\vartheta_p$ an ordinary continuous homomorphism. It vanishes on
the pentagon group. Replacing $\omega$ by $\omega^2$ inverts $E_p$
and leaves the sign unchanged.

For a finite set $\mathcal P$ of these primes, the witness of
Theorem~\ref{thm-qc-quadratic-sign-lifts} has at its selected prime $p$
the four coefficient values $(-1,1,1,1)$, and at every other prime
in $\mathcal P$ the four values $(1,1,1,1)$. Hence its $E_p$ value
is $-1$ and all the other $E_q$ values are one. Since
$p\equiv5\pmod{12}$, the integer $(p+1)/2$ is odd. The character
values on these witnesses form the identity matrix. Every finite
projection of the joint map is therefore onto; its image is compact
and hence closed, proving surjectivity onto the full product.

There are infinitely many primes congruent to five modulo twelve:
the Chebotarev theorem applied to the class $5$ in
$\operatorname{Gal}(\Q(\zeta_{12})/\Q)$ gives density $1/4$
\cite[Chapter V, Theorem 3.23, p.~164]{MilneCFT}.
The family therefore has countably infinite
rank. Conversely the marked gentle group is a compact metrizable
subspace of $\widehat{\mathbb Z}^{\times}\times\widehat F_2$.
It has countably many clopen sets, and consequently only countably
many continuous maps to $\mathbb F_2$. For completeness, a countable clopen basis exists for this compact
metrizable profinite space. Every clopen set is a finite union of basic
clopen sets by compactness. There are countably many such finite unions,
so there are countably many continuous maps to $\F_2$. This proves the
upper bound for both character spaces. The Galois assertion uses
$G_{\mathbb Q}\subset\widehat{\mathrm{GT}}$.
Each character annihilates the closed normal closure $N$ of $\GT$.
The abelian target also kills the closed commutator subgroup of
$\GTz/N$, so the joint map factors through $(\GTz/N)^{\mathrm{ab}}$.
The same finite-coordinate witnesses prove that this factor is onto.
\end{proof}

\subsection{Character kernels and the full elementary quotient}
The character family also determines the size of the full elementary
two-quotient and gives witnesses inside every finite intersection of
quadratic-character kernels.

\begin{corollary}\label{cor-qc-finite-character-kernels}
For every finite family of continuous homomorphisms
$\psi_1,\ldots,\psi_r:\GTz\to\F_2$, the group
$\GT_{0,1}\cap\bigcap_{j=1}^r\ker\psi_j$ contains an element
outside $\GT$.
\end{corollary}
\begin{proof}
Choose $r+1$ distinct primes from Theorem~\ref{thm-qc-main-quadratic}
and elements $g_1,\ldots,g_{r+1}$ of $\GT_{0,1}$ whose values under
these characters are the standard basis vectors. The linear map
\[
 \F_2^{r+1}\longrightarrow\F_2^r,\qquad
 (a_i)_i\longmapsto\left(\sum_i a_i\psi_j(g_i)\right)_{j=1}^r
\]
has a nonzero kernel vector $a$. The ordered product
$g=g_1^{a_1}\cdots g_{r+1}^{a_{r+1}}$ has multiplier one and
$\psi_j(g)=0$ for every $j$. Its values under the chosen quadratic
characters form the nonzero vector $a$. All those characters vanish
on $\GT$, so $g\notin\GT$.
\end{proof}

\begin{corollary}\label{cor-qc-maximal-elementary-quotient}
Let $J$ be either $\GT$ or its subgroup $G_{\Q}$. Define
\[
 E_J=\GTz/\overline{\langle\GTz',\ g^2\ (g\in\GTz),\ J\rangle}.
\]
This maximal elementary abelian two-quotient annihilating $J$ is
topologically isomorphic to $\F_2^{\mathbb N}$. Its quotient map
is already surjective on $\GT_{0,1}$.
\end{corollary}
\begin{proof}
The continuous characters of $E_J$ identify, by pullback, with
the continuous characters of $\GTz$ vanishing on $J$.
Theorem~\ref{thm-qc-main-quadratic} gives this vector space dimension
$\aleph_0$. Choose a basis $(\chi_n)_{n\ge1}$. Evaluation defines
a continuous homomorphism
\[
 e:E_J\longrightarrow\F_2^{\mathbb N},\qquad
 h\longmapsto(\chi_n(h))_{n\ge1}.
\]
Characters separate points of $E_J$: a nonidentity point survives
in a finite elementary abelian quotient, where a linear functional
detects it. Thus $e$ is injective. Every finite coordinate projection
of $e$ is onto, since a proper image would be annihilated by a
nonzero linear functional, contradicting independence of the
corresponding $\chi_n$. Compactness makes the image closed, so
$e$ is onto the whole product and is a homeomorphism.
Finally the multiplier on $J$ is onto $\Zh^\times$
\cite[\S1, p.~99]{Furusho2003}. For $g\in\GTz$, choose $j\in J$
with $\lambda_j=\lambda_g$. Then $gj^{-1}\in\GT_{0,1}$ and has
the same image as $g$ in $E_J$. This proves the last assertion.
\end{proof}

\subsection{The finite frame character on the multiplier-one subgroup}

Retain $\Gamma=\widehat{C_2*C_3}$, $\tau=sr$,
$F=\ker(\Gamma\to S_3)$, $x=\tau^{-2}$ and $y=sxs$.

\begin{lemma}\label{lem-qc-pure-frame-uniqueness}
Every $g=(1,f_g)\in\GT_{0,1}$ has a modular automorphism
\[
 \Psi_g(s)=sf_g,\qquad \Psi_g(r)=f_g^{-1}r,
 \qquad \Psi_g(\tau)=\tau,
\]
whose restriction to $F$ is $\phi_g$. There are unique
$\beta_g,A_g\in F$ such that
\[
 sf_g=\beta_gs\beta_g^{-1},\qquad
 f_g^{-1}r=A_grA_g^{-1}.
\]
The frame maps are continuous, $A_g\in F'$, and there is a unique
$\rho_g\in\widehat{\mathbf Z}$ with
\[
                 (\beta_g^{-1})^{\rm ab}=(\rho_g,\rho_g).
\]
\end{lemma}
\begin{proof}
The two-cycle identity gives $(sf_g)^2=1$. Conjugation by $r$
cycles $x,y,z$, so the three-cycle identity gives
$(f_g^{-1}r)^3=1$. Their product is $sr$. These assignments
therefore define an endomorphism of $\Gamma$ fixing $\tau$.
It fixes $x$, and sends $y=sxs$ to $f_g^{-1}yf_g$ by the
two-cycle identity. Its restriction to $F$ is thus the
automorphism $\phi_g$, and its quotient on $S_3$ is the identity.
Its kernel lies in $F$ and is trivial there; its image contains
$F$ and maps onto $S_3$. Hence it is an automorphism.

The torsion and centralizer theorems for a free profinite product
\cite[Theorems A and B, p.~155; Theorem B$'$, p.~159]{HerfortRibes1985}
show that $sf_g$ is conjugate to $s$, while $f_g^{-1}r$ is
conjugate to $r$ or $r^{-1}$. The latter alternative is excluded
in $\Gamma^{\rm ab}=C_6$: $f_g\in F'\subseteq\Gamma'$, and
$r,r^{-1}$ have distinct images there. The image in $S_3$ of a
conjugator centralizes the corresponding $s$ or $r$. These
centralizers in $S_3$ are their respective cyclic factors.
Right multiplication of the conjugator by a suitable element
of that factor puts it in $F$ without changing its conjugation.

The cited centralizer theorem gives
$C_\Gamma(s)=\langle s\rangle$ and
$C_\Gamma(r)=\langle r\rangle$. Both meet $F$ trivially,
proving uniqueness of the pure frames. The map
$b\mapsto bsb^{-1}$ from the compact group $F$ is injective
and is therefore a homeomorphism onto its image; the same holds
for $r$. This proves continuity of both frame maps.

From $f_g=s\beta_gs\beta_g^{-1}$ and $f_g\in F'$, the
abelian image of $\beta_g$ is fixed by the transposition of
the two coordinates. It therefore has the form
$(-\rho_g,-\rho_g)$. Similarly,
$f_g^{-1}=A_grA_g^{-1}r^{-1}$ gives
$(1-r)A_g^{\rm ab}=0$. Conjugation by $r$ on the ordered
abelian basis has matrix
$\left(\begin{smallmatrix}0&-1\\1&-1\end{smallmatrix}\right)$;
the determinant of one minus this matrix is three.
Multiplication by three is injective on
$\widehat{\mathbf Z}^{2}$, so $A_g^{\rm ab}=0$.
\end{proof}

For the following calculations all matrices are over $\mathbf F_3$.
Put
\[
 U=\begin{pmatrix}1&1\\0&1\end{pmatrix},\quad
 L=\begin{pmatrix}1&0\\-1&1\end{pmatrix},\quad
 S=ULU=\begin{pmatrix}0&1\\-1&0\end{pmatrix},\quad
 R=-UL=\begin{pmatrix}0&-1\\1&-1\end{pmatrix}.
\]
Then $S^2=-I$, $R^3=I$, and $SR=U^{-1}$.
Define the signed homomorphism on the free group by
\[
 q_3:F\longrightarrow\mathrm{SL}_2(\mathbf F_3),\qquad
 q_3(x)=U^2,\quad q_3(y)=L^2.
\]
For the frames of Lemma~\ref{lem-qc-pure-frame-uniqueness}, write
\[
 a_g=q_3(A_g),\qquad b_g=q_3(\beta_g),\qquad
 v_g=U^{2\rho_g},\qquad
 T_g=a_g^{-1}v_g,\quad W_g=b_g^{-1}v_g.
\]

\begin{proposition}\label{prop-qc-cm-parity-one}
For every $g\in\GT_{0,1}$ one has
\[
 T_g\in\langle-I,R\rangle\simeq C_6,
 \qquad W_g\in\langle S\rangle\simeq C_4.
\]
Both maps are continuous homomorphisms. Define
$\epsilon_3:\langle-I,R\rangle\to\mathbf F_2$ and
$\epsilon_2:\langle S\rangle\to\mathbf F_2$ by
\[
 T\binom{1}{-1}=(-1)^{\epsilon_3(T)}\binom{1}{-1},
 \qquad \epsilon_2(S^j)=j\bmod2.
\]
Then
\[
 \delta_1:\GT_{0,1}\longrightarrow\mathbf F_2,
 \qquad \delta_1(g)=\epsilon_3(T_g)+\epsilon_2(W_g)
\]
is a continuous homomorphism.
\end{proposition}
\begin{proof}
Let $e_y:F\to\widehat{\mathbf Z}$ be the second abelian
coordinate. Checking the following two homomorphism identities
on the free generators proves them on all of $F$:
\begin{equation}
 \begin{split}
 q_3(sws)&=S q_3(w)S^{-1},\\
 q_3(rwr^{-1})&=(-I)^{e_y(w)\bmod2}
                       R q_3(w)R^{-1}.
 \end{split}
 \label{eq-qc-cm-signed-action}
\end{equation}
For the second identity, $r$ sends $x$ to $y$ and $y$ to
$(xy)^{-1}$; matrix multiplication gives
$RU^2R^{-1}=L^2$ and
$RL^2R^{-1}=-q_3((xy)^{-1})$. The central sign in \eqref{eq-qc-cm-signed-action} is
therefore essential. It is one on $A_g$, because
$A_g\in F'$.

The two frame equations now give exact signed equalities
\[
 S q_3(f_g)=b_g S b_g^{-1},\qquad
 q_3(f_g)^{-1}R=a_g R a_g^{-1}.
\]
In the first equality one uses $S^2=-I$; in the second one
uses \eqref{eq-qc-cm-signed-action} and $A_g^{\rm ab}=0$. Multiplication yields
\begin{equation}
 b_g S b_g^{-1}a_g R a_g^{-1}=SR=U^{-1}.
 \label{eq-qc-cm-signed-product}
\end{equation}
Thus the sign of the product has been fixed in
$\mathrm{SL}_2(\mathbf F_3)$ itself.

For an explicit finite calculation put
\[
 J=\begin{pmatrix}1&1\\1&-1\end{pmatrix},\qquad
 Q_8=\{\pm I,\pm S,\pm J,\pm SJ\}.
\]
One has $S^2=J^2=-I$, $SJ=-JS$, and
\[
 RSR^{-1}=-SJ,\quad RJR^{-1}=-S,\quad R(SJ)R^{-1}=J.
\]
The group $\langle S,R\rangle$ contains $U=(SR)^{-1}$ and
$L=SUS^{-1}$, hence all elementary generators of
$\mathrm{SL}_2(\mathbf F_3)$. The displayed equations show
that $Q_8$ is normal, of index three. They also give
\[
 C_{Q_8}(S)=\langle S\rangle,\qquad
 C_{Q_8}(R)=\{I,-I\}.
\]

The image of $A_g\in F'$ lies in $Q_8$, since the quotient by
$Q_8$ is abelian. In that quotient $q_3(x)$ and $q_3(y)$ both
have the class of $U^2$. Since
$\beta_g^{\rm ab}=(-\rho_g,-\rho_g)$, the class of $b_g$ is
$U^{-4\rho_g}=U^{2\rho_g}=v_g$. Also $R$ has the class of $U^2$,
because $SR=U^{-1}$ and $S\in Q_8$.
Consequently
\[
       a'=v_g^{-1}a_gR^{\rho_g}\in Q_8,\qquad
       b'=v_g^{-1}b_g\in Q_8.
\]
The matrix $v_g$ commutes with $SR=U^{-1}$. Equation~\eqref{eq-qc-cm-signed-product}
therefore becomes
\[
                         b'S(b')^{-1}a'R(a')^{-1}=SR.
\]
Conjugation in $Q_8$ sends $S$ to $S$ or $-S$. The second
value would force $a'R(a')^{-1}=-R$, whose order is six,
whereas the left side has order three. Thus $b'$ centralizes
$S$ and $a'$ centralizes $R$. The displayed centralizers give
\[
               T_g=\pm R^{\rho_g},\qquad W_g\in\langle S\rangle,
\]
which proves the asserted domains of both sign maps.

The same calculation gives the covariance identity
\begin{equation}
 q_3\phi_g(w)=v_gq_3(w)v_g^{-1}\qquad(w\in F).
 \label{eq-qc-cm-covariance}
\end{equation}
For $x$ this holds because $v_g$ is a power of $U$.
For $y$, the formula $b_g=v_gb'$ with $b'$ commuting with $S$
gives $q_3(f_g)=Sv_gS^{-1}v_g^{-1}$. Thus, entirely inside $F$,
\[
 \begin{split}
 q_3(\phi_g(y))
 &=q_3(f_g)^{-1}(SU^2S^{-1})q_3(f_g)\\
 &=v_g(SU^2S^{-1})v_g^{-1},
 \end{split}
\]
where the cancellation uses $[v_g,U^2]=1$.
Equality on the free generators proves
\eqref{eq-qc-cm-covariance} on $F$.

Finally normalized multiplication and uniqueness of the frames give
\[
 \Psi_{gh}=\Psi_g\Psi_h,\qquad
 \beta_{gh}=\Psi_g(\beta_h)\beta_g,\qquad
 A_{gh}=\Psi_g(A_h)A_g.
\]
The first equality follows on $s$ from
$f_{gh}=f_g\phi_g(f_h)$ and then on $r$, since both maps fix
$\tau$. On abelianization the frame formula yields
$\rho_{gh}=\rho_g+\rho_h$, hence $v_{gh}=v_gv_h$.
Applying \eqref{eq-qc-cm-covariance} to the frame formulas gives
\[
 \begin{split}
 T_{gh}&=(v_ga_hv_g^{-1}a_g)^{-1}v_gv_h
                  =a_g^{-1}v_ga_h^{-1}v_h=T_gT_h,\\
 W_{gh}&=(v_gb_hv_g^{-1}b_g)^{-1}v_gv_h=W_gW_h.
 \end{split}
\]
The frame maps and all finite evaluations are continuous.
The matrix $R$ fixes $(1,-1)$, while $-I$ negates it;
thus $\epsilon_3$ is a homomorphism, as is $\epsilon_2$.
Their sum gives the claimed continuous character.
\end{proof}

\begin{proposition}\label{prop-qc-published-cm-parity}
The character $\delta_1$ restricts to the character $\delta$ of
\cite[Definition~14 and Lemma~13]{Hexagon940} on its domain
\[
 H_0=\{g\in\GT_{0,1}:\rho_g\equiv0\pmod3\}.
\]
\end{proposition}
\begin{proof}
The published marking, with braid generators $u,v$ and central quotient $(uv)^3=1$, has $s=uvu$, $r=uv$, $sr=u^{-1}$,
$x=u^2$ and $y=v^2$. Thus its $x=(sr)^{-2}$ and $y=sxs$
are the generators used here. Uniqueness of the pure frames
identifies both of its frames with $A_g,\beta_g$, and its
abelian frame coordinate $\rho_2(g)$ is $\rho_g$.
The cited lemma defines a shear $t_g\in\mathbf Z/12$ with
$t_g\equiv0\pmod4$ and $t_g\equiv-\rho_g\pmod3$.
Its domain $t_g=0$ is therefore exactly the displayed $H_0$.
On this subgroup $v_g=I$, so $T_g=a_g^{-1}$ and $W_g=b_g^{-1}$.
The published signed representation reduces to $q_3$ on $F$,
and its two characters are the signs of $a_g$ and $b_g$ in
$\langle-I,R\rangle$ and $\langle S\rangle$.
Inversion leaves a homomorphism to $\mathbf F_2$ unchanged.
Consequently $\delta_1|_{H_0}=\epsilon_3(a_g)+\epsilon_2(b_g)=\delta$.
\end{proof}

\begin{corollary}\label{cor-qc-trivial-finite-frames}
Let $q:\Gamma\twoheadrightarrow D$ be a finite quotient whose order
has no prime divisors other than two and three. The set
\[
 K(q)=\{g\in\GT_{0,1}:q(\beta_g)=q(A_g)=1\}
\]
is a closed subgroup, and the joint character map gives a surjection
\[
       (\vartheta_p)_{p\equiv5\ (12)}:
                  K(q)\twoheadrightarrow\prod_{p\equiv5\ (12)}\mathbf F_2.
\]
\end{corollary}
\begin{proof}
For $g\in K(q)$, the frame equations give $q\Psi_g=q$ on $s,r$,
and hence on $\Gamma$. The ordered frame formulas in the proof of
Proposition~\ref{prop-qc-cm-parity-one} therefore preserve their
identity values under multiplication. The inverse frames are
$\Psi_g^{-1}(\beta_g^{-1})$ and $\Psi_g^{-1}(A_g^{-1})$, and
$q\Psi_g^{-1}=q$. Thus $K(q)$ is a subgroup. Continuity of the
frame maps makes it closed in the compact group $\GT_{0,1}$.

To check its witnesses after every normalization in
Theorem~\ref{thm-qc-quadratic-sign-lifts}, choose $m$ divisible by
six and by $\exp D$. The chosen finite conjugators have identity
image in $D$, and the central-refinement and compactness construction
retains all three values in the full conjugators. Their images in
the simultaneous homology quotient lie in its elementary kernel,
which maps trivially to $S_3$; thus the full conjugators lie in $F$.
Conjugating by the inverse of the third conjugator multiplies the
other conjugators by an element with identity $D$-value. They still
have identity $D$-values and the map now fixes $\tau$.

The resulting map has $\Phi(s)=sf$, with
$f^{\rm ab}=(a,-a)$ and $a\in m\widehat{\mathbf Z}$.
The second correction is conjugation by $x^a$, whose image in $D$
is one because $\exp D$ divides $m$. It replaces $f$ by
$y^af x^{-a}\in F'$ and multiplies both pure frames by $x^a$.
Their $D$-values remain one. The final map is exactly $\Psi_g$,
and uniqueness identifies its retained conjugators with
$\beta_g,A_g$.

For every finite set $\mathcal P$ of the specified primes,
Theorem~\ref{thm-qc-quadratic-sign-lifts} therefore supplies
elements of $K(q)$ whose theta values on $\mathcal P$ are its
standard basis vectors. Products in $K(q)$ give every vector in
that finite target. The compact joint image is closed and its
finite projections are all onto, so it is the whole product.
\end{proof}

\begin{corollary}\label{cor-qc-cm-parity-kernel}
The characters of Theorem~\ref{thm-qc-main-quadratic} are jointly
surjective on the kernel of the finite frame character:
\[
 (\vartheta_p)_p:\ker\delta_1
                \twoheadrightarrow\prod_{p\equiv5\ (12)}\mathbf F_2.
\]
\end{corollary}
\begin{proof}
Let $a_3:F\to(\mathbf Z/3)^2$ be abelianization modulo three in
the ordered basis $x,y$. Set
\[
 K_0=\ker(q_3,a_3),\qquad
 L_0=\bigcap_{t\in\Gamma/F}tK_0t^{-1},\qquad
 q:\Gamma\to D=\Gamma/L_0.
\]
The group $F/K_0$ embeds in
$\mathrm{SL}_2(\mathbf F_3)\times(\mathbf Z/3)^2$,
whose order is $24\cdot9$. The core embedding
$F/L_0\hookrightarrow(F/K_0)^6$ and the quotient
$\Gamma/F=S_3$ show that $D$ is a finite group with prime
divisors only two and three.

For $g\in K(q)$ both frames belong to $L_0\subseteq K_0$.
Hence $a_g=b_g=I$ and $\rho_g\equiv0\pmod3$.
It follows that $v_g=I$, so $T_g=W_g=I$ and
$\delta_1(g)=0$. The subgroup $K(q)$ is therefore contained in
$\ker\delta_1$. Its joint theta image is already the whole product
by Corollary~\ref{cor-qc-trivial-finite-frames}, proving the result.
\end{proof}

\subsection{An extension through every multiplier}

We retain the modular marking, the character $\delta_1$ on
$H_1=\GT_{0,1}$, and the matrices $U,L,S,R$ of
Proposition~\ref{prop-qc-cm-parity-one}. All matrix calculations
without another modulus in this subsection are over $\F_3$.
The following construction retains the central signs when the
multiplier is arbitrary.

Write
\[
 \widehat B_3=\langle u,v\mid uvu=vuv\rangle,\qquad
 \mathfrak s=uvu,\quad\mathfrak r=uv,\quad c=(uv)^3.
\]
Its quotient by $\overline{\langle c\rangle}$ is $\Gamma$;
the images of $\mathfrak s,\mathfrak r$ are $s,r$, and
$\tau=sr=u^{-1}$ in this quotient. The free subgroup on
$u^2,v^2$ maps isomorphically to $F$: the homomorphism from
the free profinite group on $x,y$ sending them to $u^2,v^2$
is a section of this projection on $F$. We use this section
when lifting pure words to $\widehat B_3$.
The central kernel is $\widehat{\Z}$ generated by $c$.
Indeed the quotient presentation identifies the kernel with
its closed central cyclic subgroup, and the degree homomorphism
$d(u)=d(v)=1$ sends $c$ to $6$, so its parametrization by
$\widehat{\Z}$ is injective.

For $g=(\lambda_g,f_g)\in\GTz$, the braid automorphism is
\[
 \widehat\Phi_g(u)=u^{\lambda_g},\qquad
 \widehat\Phi_g(v)=f_g(u^2,v^2)^{-1}v^{\lambda_g}f_g(u^2,v^2),
 \qquad \widehat\Phi_g(c)=c^{\lambda_g}.
\]
We use the braid action in
\cite[\S1.3, Proposition~4, proof of (i)$\Rightarrow$(iii)]{HS},
and the unique pure frame $\beta_g$ and its coordinate from
\cite[Lemmas~5 and~7]{Hexagon940}.
Denote its action on $\Gamma$ by $\Psi_g$. Thus
\[
 \Psi_g(s)=\beta_gs\beta_g^{-1},\qquad
 (\beta_g^{-1})^{\rm ab}=(\rho_g,\rho_g),\qquad
 \beta_{gh}=\Psi_g(\beta_h)\beta_g.
\]
This $\rho_g$ restricts to the coordinate already defined on $H_1$.
In the braid group, comparison of degrees gives the signed lift
\begin{equation}
 \widehat\Phi_g(\mathfrak s)
    =c^{M_g}\beta_g\mathfrak s\beta_g^{-1},
 \qquad M_g=(\lambda_g-1)/2.
 \label{eq-qc-all-multiplier-square-frame}
\end{equation}

\begin{lemma}\label{lem-qc-all-multiplier-matrices}
For every prime $\ell$ there is a unique continuous matrix
\[
 D_{g,\ell}=\begin{pmatrix}\lambda_{g,\ell}&b_{g,\ell}\\0&1\end{pmatrix}
\]
such that $\widetilde q_\ell\widehat\Phi_g
=\operatorname{Int}(D_{g,\ell})\widetilde q_\ell$, where
$\widetilde q_\ell(u)=U$ and $\widetilde q_\ell(v)=L$;
here $U,L$ are the same integer matrices viewed over $\Z_\ell$.
Moreover $D_{gh,\ell}=D_{g,\ell}D_{h,\ell}$.
Write $D_g$ for its reduction at three. For $g\in H_1$,
$D_g=U^{2\rho_g}=v_g$. The combined reduction at four and
three is $D_{g,12}=U^{8\rho_g}$ on $H_1$; in particular it
is the identity on $N_0=\{g\in H_1:\rho_g=0\}$.
\end{lemma}
\begin{proof}
The map $\widetilde q_\ell$ is onto: powers of $U,L$ give
all upper and lower elementary unipotents over $\Z_\ell$,
and elimination over this local ring generates $\mathrm{SL}_2(\Z_\ell)$.
We apply Marin's braid-representation rigidity calculation
\cite[\S4, Lemma~4.3, pp.~775--776]{Marin2008} over the integral
ring $\Z_\ell$. Its hypotheses concern the braid relation and
the two matrix images, so they apply to the braid automorphism
of every $g\in\GTz$ used here.
Put $a=\lambda_{g,\ell}$ and
$M=\widetilde q_\ell\widehat\Phi_g(v)
=\left(\begin{smallmatrix}\alpha&b\\d&2-\alpha\end{smallmatrix}\right)$.
It is conjugate to $L^a$, hence has trace two and determinant one.
The image of $\widetilde q_\ell\widehat\Phi_g$ is nonabelian
by surjectivity, which excludes Marin's equal-generator case.
His matrix formula gives $d=-a^{-1}$ and $b=a(\alpha-1)^2$.
In our left-conjugation normalization, this is
\[
 M=D_{g,\ell}L D_{g,\ell}^{-1},\qquad
 D_{g,\ell}=\begin{pmatrix}a&a(1-\alpha)\\0&1\end{pmatrix}.
\]
This also conjugates $U$ to $U^a$ and depends continuously on $g$.
For the exact change from Marin's right-conjugation convention,
put $r=a(\alpha-1)$ and
$h=\left(\begin{smallmatrix}1&r\\0&a\end{smallmatrix}\right)$.
Then $D_{g,\ell}=a h^{-1}$, so $D_{g,\ell}A D_{g,\ell}^{-1}
=h^{-1}Ah$ for every matrix $A$.
A matrix commuting with both $U$ and $L$ is scalar. The specified
lower-right entry proves uniqueness, and then the composition law.
On $H_1$, Proposition~\ref{prop-qc-cm-parity-one} gives the
same action on $q_3(F)$ by conjugation with $v_g$.
The matrices $U^2,L^2$ generate $\mathrm{SL}_2(\F_3)$;
its centralizer in $\mathrm{GL}_2(\F_3)$ is scalar.
The lower-right entries of $D_g,v_g$ are one, so $D_g=v_g$.
Modulo four the pure images $U^2,L^2$ commute. Thus
$q_4(f_g)=I$ on $H_1$, and the upper-unipotent reduction
of $D_{g,2}$ commutes with $L$. Direct multiplication forces
its upper-right entry to be zero. The Chinese remainder
isomorphism combines $D_{g,4}=I$ and $D_g=U^{2\rho_g}$
to give $D_{g,12}=U^{8\rho_g}$.
\end{proof}

For any $g$, define $\varepsilon_g\in\{1,-1\}$ by
$\varepsilon_g\equiv\lambda_g\pmod3$, and put
$e_g=(1-\varepsilon_g)/2\in\{0,1\}$ and
$m_g=M_g\bmod2\in\{0,1\}$. Both $e_g$ and $m_g$ are
additive modulo two under multiplication in $\GTz$.
There is a unique $\eta_g\in F$ such that
\begin{equation}
 \Psi_g(r)=\gamma_g r^{\varepsilon_g}\gamma_g^{-1},
 \qquad \gamma_g=\eta_gs^{e_g}.
 \label{eq-qc-cubic-frame-all-multipliers}
\end{equation}
For existence, the torsion theorem
\cite[Theorems~A and~B, p.~155]{HerfortRibes1985}
puts the element of order three in a conjugate of the cubic
factor. The action on $\Gamma^{\rm ab}=C_6$ fixes its exponent
as $\varepsilon_g$. Since the action on $S_3$ is the identity,
the conjugator has image in $s^{e_g}\langle r\rangle$.
Multiplication on the right by a power of $r$ makes that image
$s^{e_g}$. Two such conjugators differ by an element of
$C_\Gamma(r)\cap F=1$, proving uniqueness. Their graphs are
closed on the two clopen multiplier subsets, so $\eta_g$ is continuous.

The exact abelianization of this frame is
\begin{equation}
 \eta_g^{\rm ab}=(h_g,-h_g),\qquad
 h_g=(\lambda_g-\varepsilon_g)/6.
 \label{eq-qc-cubic-frame-degree}
\end{equation}
To verify it, work in $\Gamma/F'$. The two coordinates of
$\beta_g^{\rm ab}$ are equal, so $\Psi_g(s)=s$ in this quotient.
As $\Psi_g(\tau)=\tau^{\lambda_g}$ and $\tau^2=x^{-1}$,
it follows that $\Psi_g(r)=r x^{-M_g}$.
Conjugation by $r$ on $F^{\rm ab}$ is
$C=\left(\begin{smallmatrix}0&-1\\1&-1\end{smallmatrix}\right)$;
also $sr^{-1}s=rx$. Thus the column $b=\eta_g^{\rm ab}$ satisfies
\[
 (I-C)b=-(M_g+e_g)C\binom10=\binom0{-M_g-e_g}.
\]
The unique solution is $(h_g,-h_g)$ with
$h_g=(M_g+e_g)/3=(\lambda_g-\varepsilon_g)/6$.
The divisions are defined because $\lambda_g$ is odd and
has the specified residue modulo three. Injectivity of
multiplication by three in $\widehat\Z$ proves uniqueness.

Lift $\gamma_g$ to
$\widetilde\gamma_g=\eta_g\mathfrak s^{e_g}\in\widehat B_3$.
Equation~\eqref{eq-qc-cubic-frame-degree} gives
$d(\widetilde\gamma_g)=3e_g$. Define
\[
 C_g=\widetilde q_3(\widetilde\gamma_g),\qquad
 \mathsf T_g=C_g^{-1}D_g,\qquad
 \mathsf W_g=q_3(\beta_g)^{-1}D_g.
\]
The lift of the cubic frame equation differs by
$c^{(\lambda_g-\varepsilon_g)/3}$; this exponent is $2h_g$,
so its signed image at three is one. As $R=-UL$, we obtain
\begin{equation}
 \mathsf T_gR\mathsf T_g^{-1}=R^{\varepsilon_g},\qquad
 \mathsf W_gS\mathsf W_g^{-1}=(-1)^{m_g}S,
 \qquad \det\mathsf T_g=\det\mathsf W_g=(-1)^{e_g}.
 \label{eq-qc-global-normalizer-domains}
\end{equation}
The square-frame identity here follows from
\eqref{eq-qc-all-multiplier-square-frame} and
$\widetilde q_3(c)=-I$.

Every matrix normalizing $\langle R\rangle$ preserves the line
$\mathcal L=\F_3(1,-1)$; define $\epsilon_3(T)\in\F_2$
by its scalar $(-1)^{\epsilon_3(T)}$ on this line.
This is a homomorphism on that normalizer.
Put $\alpha=I+S$ and $J=\operatorname{diag}(1,-1)$.
The normalizer of $\langle S\rangle$ in $\mathrm{GL}_2(\F_3)$ is
\[
 \{\alpha^nJ^m:n\in\Z/8,\ m\in\Z/2\},\qquad
 \alpha^2=-S,\quad J\alpha J=\alpha^3.
\]
Indeed $S^2=-I$ has irreducible polynomial $t^2+1$ over $\F_3$;
its commuting algebra is $\F_9$, whose nonzero elements are
generated by $I+S$. Conjugation by $J$ is its nontrivial field
automorphism, and a normalizer either fixes $S$ or sends it to
$-S$. This proves the displayed description and uniqueness.
Thus write
\[
 \mathsf W_g=\alpha^{n_g}J^{m_g},\qquad
 n_g\in\{0,\ldots,7\},\qquad n_g\equiv e_g+m_g\pmod2.
\]
The last equality follows from the determinant in
\eqref{eq-qc-global-normalizer-domains}, since
$\det\alpha=\det J=-1$.

\begin{proposition}\label{prop-qc-global-signed-character}
The formula
\[
 \delta_*(g)=\epsilon_3(\mathsf T_g)
                  +\lfloor n_g/2\rfloor+e_gm_g\pmod2
\]
defines a continuous character $\GTz\to\F_2$ whose restriction
to $H_1$ is $\delta_1$. The two characters
$g\mapsto\epsilon_3(T_g)$ and $g\mapsto\epsilon_2(W_g)$ on
$H_1$ are individually invariant under conjugation by $\GTz$.
\end{proposition}
\begin{proof}
The pure square-frame composition law and
Lemma~\ref{lem-qc-all-multiplier-matrices} give
$\mathsf W_{gh}=\mathsf W_g\mathsf W_h$. Consequently
\[
 n_{gh}=n_g+3^{m_g}n_h\pmod8,\qquad
 m_{gh}=m_g+m_h\pmod2.
\]
Uniqueness in \eqref{eq-qc-cubic-frame-all-multipliers} gives
$\gamma_{gh}=\Psi_g(\gamma_h)\gamma_g$ in $\Gamma$.
Their chosen braid lifts have the exact central discrepancy
\[
 \widehat\Phi_g(\widetilde\gamma_h)\widetilde\gamma_g
       =c^{k(g,h)}\widetilde\gamma_{gh},\qquad
 k(g,h)=\frac{\lambda_g e_h+e_g-e_{gh}}2
       =e_h(M_g+e_g).
\]
Here $e_{gh}$ is represented by zero or one, so the last equality
uses $e_{gh}=e_g+e_h-2e_ge_h$ as an integer.
Degrees determine the discrepancy because the central kernel
is parametrized injectively by $\widehat\Z$.
Applying the signed representation and then taking inverses gives
\[
 \mathsf T_{gh}=(-I)^{e_h(m_g+e_g)}\mathsf T_g\mathsf T_h.
\]
Its line-sign therefore has additive defect $e_h(m_g+e_g)$.

For completeness, the other defect can be computed without a
choice of representatives modulo eight. Put
$a_g=n_g\bmod2=e_g+m_g$. Since $3^{m_g}=1+2m_g$,
\[
 \lfloor n_{gh}/2\rfloor
 -\lfloor n_g/2\rfloor-\lfloor n_h/2\rfloor
 =a_ga_h+m_ga_h=e_g(e_h+m_h)\pmod2.
\]
Changing a representative by eight changes its half by four,
which does not affect this equality. The additive defect of
$e_gm_g$ is $e_gm_h+e_hm_g$. Adding these two defects gives
$e_h(m_g+e_g)$, exactly the defect of the line-sign.
Their sum has zero defect. All entries and finite coordinates
are continuous, proving the character assertion.

For $g\in H_1$, one has $e_g=m_g=0$, $\eta_g=A_g$ and
$D_g=v_g$. Hence $\mathsf T_g=T_g$ and $\mathsf W_g=W_g$.
Here $n_g$ is even and
$\alpha^{n_g}=S^{-n_g/2}$, so
$\epsilon_2(W_g)=n_g/2\pmod2$. The formula becomes exactly
$\epsilon_3(T_g)+\epsilon_2(W_g)=\delta_1(g)$.
For $h\in H_1$ and arbitrary $g$, the multiplier-dependent
signs in the laws for $\mathsf T_{ghg^{-1}}$ and
$\mathsf T_{gg^{-1}}$ cancel, giving
\[
 T_{ghg^{-1}}=\mathsf T_gT_h\mathsf T_g^{-1},\qquad
 W_{ghg^{-1}}=\mathsf W_gW_h\mathsf W_g^{-1}.
\]
Conjugation in the cubic normalizer preserves the scalar on
its fixed line. Conjugation in the square normalizer sends
$S$ to $S$ or $S^{-1}$, which have the same class modulo
$\langle-I\rangle$. Both asserted sign invariances follow.
\end{proof}

\begin{theorem}\label{thm-qc-global-cm-character}
There is a unique continuous character $\Delta:\GTz\to\F_2$
which restricts to $\delta_1$ on $H_1$ and is zero on $G_{\Q}$.
For every $g\in\GTz$ and every $\sigma\in G_{\Q}$ with
$\chi(\sigma)=\lambda_g$, its formula is
\[
                   \Delta(g)=\delta_1(g\sigma^{-1}).
\]
It is zero on $\GT$. Equivalently, it is the unique continuous
character zero on $G_{\Q}$ and agreeing with $\delta_1$ on
$N_0=\{g:\lambda_g=1,\ \rho_g=0\}$.
\end{theorem}
\begin{proof}
By Kronecker--Weber, every continuous quadratic character of
$G_{\Q}$ factors through its cyclotomic character
\cite[Chapter~I, Theorem~4.16, pp.~49--50]{MilneCFT}.
Apply this to the restriction of $\delta_*$ from
Proposition~\ref{prop-qc-global-signed-character}. There is a
unique continuous $\kappa:\widehat\Z^\times\to\F_2$ with
$\delta_*(\sigma)=\kappa(\chi(\sigma))$ on $G_{\Q}$.
Cyclotomic surjectivity gives uniqueness and continuity of the
factored map. Define
\[
                    \Delta(g)=\delta_*(g)+\kappa(\lambda_g).
\]
This is a continuous character, zero on $G_{\Q}$, and it
restricts to $\delta_1$ on $H_1$. Subtracting the value at any
$\sigma$ with the same multiplier gives the stated formula,
so the formula is independent of that choice.
Every $g$ has such a decomposition $(g\sigma^{-1})\sigma$;
the two required restrictions therefore also prove uniqueness.

By \cite[Theorem~2]{Hexagon940}, each element of $\GT$ is
a product $h\sigma$ with $\sigma\in G_{\Q}$ and
$\lambda_h=1$, $\rho_h=0$. On this normalized subgroup,
Proposition~\ref{prop-qc-published-cm-parity} identifies
$\delta_1$ with the published $\delta$. Its value is zero
by \cite[Theorem~3]{Hexagon940}. Thus $\Delta(h\sigma)=0$.

To verify the last uniqueness formulation, we prove
$\GTz=N_0G_{\Q}$. On $H_1$, the coordinate $\rho$ is even,
and on $G_{\Q}$ it is the Kummer cocycle of the compatible
positive roots of two \cite[Lemma~7(c),(d)]{Hexagon940}.
Its image on $G_{\Q(\mu_\infty)}$ is exactly
$2\widehat\Z$. Indeed this image is a closed additive subgroup
$J\subset\widehat\Z$, hence an ideal, and
\[
 J\subset n\widehat\Z
 \quad\Longleftrightarrow\quad
 2^{1/n}\in\Q(\mu_\infty).
\]
The radical belongs to this field for $n=1,2$, with
$\sqrt2=\zeta_8+\zeta_8^{-1}$. For $n>2$, its polynomial
$X^n-2$ is Eisenstein and its real root field omits a nonreal
conjugate, so it is not normal over $\Q$ and cannot be a
subfield of an abelian extension. These divisibility conditions
give $J=2\widehat\Z$. For $h\in H_1$, choose
$\sigma\in G_{\Q(\mu_\infty)}$ with $\rho_\sigma=\rho_h$.
Then $h\sigma^{-1}\in N_0$. Combining this with cyclotomic
surjectivity proves the asserted decomposition, and therefore
uniqueness from the restrictions to $N_0$ and $G_{\Q}$.
\end{proof}

\subsection{A nonzero frame in the third derived subgroup}

All derived subgroups and lower central terms in this subsection
are closed. The relative form of the lifting theorem preserves a
central frame even when the induced quotient automorphism is the identity.

\begin{lemma}\label{lem-qc-relative-pronilpotent-product}
Let $U$ be a closed normal subgroup of a profinite group $\Lambda$,
put $R_U=\bigcap_n\gamma_n(U)$, and let $O^p(U)$ be the kernel
of the maximal pro-$p$ quotient of $U$. The canonical maps give
\[
 U/R_U\simeq\prod_p U/O^p(U),\qquad
 \Lambda/R_U\simeq
 \left\{(a_p)_p\in\prod_p\Lambda/O^p(U):
             a_p\bmod U\text{ is independent of }p\right\}.
\]
\end{lemma}
\begin{proof}
Every map to a finite nilpotent group kills a lower central term.
Conversely an element outside some closed $\gamma_n(U)$ survives
in a finite quotient of the nilpotent profinite group $U/\gamma_n(U)$.
Thus $R_U$ is the intersection of all finite nilpotent kernels.
A finite nilpotent group is the product of its Sylow subgroups,
so $R_U=\bigcap_pO^p(U)$. This proves injectivity of the first map.
For finitely many finite $p$-group quotients at distinct primes,
the joint image is their full product: exponents with the prescribed
residues modulo their coprime orders isolate each factor.
Compactness therefore makes the first map onto.
The subgroups $O^p(U)$ are characteristic in $U$ and normal in
$\Lambda$. The second map has the same kernel. To lift a tuple,
choose an element of $\Lambda$ above its common value in $\Lambda/U$;
after dividing by that element in each coordinate, the first
isomorphism lifts the remaining tuple in the kernel product.
Both continuous bijections are homeomorphisms by compactness.
\end{proof}

\begin{lemma}\label{lem-qc-coprime-centralizer-value}
Let a cyclic group $\langle r\rangle$ of order three act on a
pro-two group $P$, and let $P\twoheadrightarrow C_2$ be an
equivariant epimorphism with trivial action on the target.
Then $C_P(r)\to C_2$ is onto.
\end{lemma}
\begin{proof}
First let $P$ be finite, put $K=\ker(P\to C_2)$, and choose
$c_0$ above a prescribed target value. In $K\rtimes\langle r\rangle$,
the subgroups generated by $r$ and $c_0rc_0^{-1}$ are complements
to $K$. Their conjugacy by $K$ follows from the finite-center
induction in the proof of Corollary~\ref{cor-qc-pro-prime-pair},
using the abelian-kernel theorem
\cite[Theorem~24.1(b), pp.~81--82]{Lassueur}.
Conjugacy of these complements identifies their specified generators,
since both generators project to the same element of $C_3$.
Thus a correction $k\in K$ makes $c=kc_0$ commute with $r$,
without changing its target value.
For profinite $P$, take the $r$-invariant open normal subgroups
contained in the kernel of the target map. They form a cofinal
system, by intersecting the three conjugates of an open normal
subgroup. The finite argument gives a nonempty closed set of
solutions modulo each one. A finite intersection of these solution
sets contains the solution for the intersection subgroup.
Compactness gives a solution commuting with $r$ in $P$ itself.
\end{proof}

Define the projective congruence representation
\[
 q:\Gamma\longrightarrow Q_{12}
     =\mathrm{SL}_2(\Z/12)/\langle-I\rangle,
 \qquad q(s)=[S],\quad q(r)=[R],\quad R=-UL,
\]
and let $q_{12}:F\to\mathrm{SL}_2(\Z/12)$ be its signed pure
lift, with $x\mapsto U^2$, $y\mapsto L^2$.
The pure image is
$E_{12}=V_4\times\mathrm{SL}_2(\F_3)$, where
$V_4=\{I,U^2,L^2,U^2L^2\}$ modulo four; it does not contain
$-I$, so it embeds in $Q_{12}$
\cite[Lemma~12(a)]{Hexagon940}.

\begin{theorem}\label{thm-qc-deep-cm-witness}
There is an element $e=(1,f)\in H_1$ with
\[
 f\in R_{\rm nil}(F'')\subset F''',\qquad \rho_e=0,
 \qquad \delta_1(e)=\Delta(e)=1.
\]
Its modular automorphism fixes $\tau$, induces the identity
modulo $R_{\rm nil}(F'')$, and satisfies $q\Psi_e=q$.
Its unique pure torsion frames have
\[
 \beta_e\in R_{\rm nil}(F''),\qquad A_e\in F'',\qquad
 q_{12}(\beta_e)=I,\quad q_{12}(A_e)=5I.
\]
In particular it acts identically on $F/F'''$ and on
$\Gamma/\Gamma''$.
\end{theorem}
\begin{proof}
Set $z=(xy)^{-1}$ and use the commutator convention
$[a,b]=aba^{-1}b^{-1}$. The finite word
\[
 a=[x^2,y^2],\qquad b=[y^2,z^2],\qquad w=[a,b]\in F''
\]
has the following signed images, obtained by multiplication:
\[
\begin{array}{c|ccc}
 &q_{12}(a)&q_{12}(b)&q_{12}(w)\\\hline
 \bmod3&
 \begin{pmatrix}1&1\\1&2\end{pmatrix}&
 \begin{pmatrix}0&2\\1&0\end{pmatrix}&-I\\[3pt]
 \bmod4&I&I&I\\[3pt]
 \bmod12&
 \begin{pmatrix}1&4\\4&5\end{pmatrix}&
 \begin{pmatrix}9&8\\4&9\end{pmatrix}&5I
\end{array}
\]
The first two matrices modulo three square to $-I$ and
anticommute. They generate a quaternion group of order eight,
normal in $\mathrm{SL}_2(\F_3)$: conjugation by its generators
$U^2,L^2$ preserves this group, as direct multiplication verifies.
The quotient has order three, so the derived subgroup is contained
in this quaternion group; the two displayed commutators give the
reverse inclusion. Its own derived subgroup is $\{I,-I\}$.
Modulo four the pure image is abelian. It follows that
\[
 q_{12}(F'')\subset\{I,5I\},
\]
and $w$ gives equality. Write $\zeta=[5I]\in Q_{12}$; it is
central of order two.

Put $U_*=F''$ and $R_*=R_{\rm nil}(U_*)$.
Lemma~\ref{lem-qc-relative-pronilpotent-product} decomposes
$U_*/R_*$ into its pro-$p$ factors. The map $q$ kills $R_*$,
since its image of $U_*$ is the nilpotent group
$\langle\zeta\rangle$. Its restriction to the pro-two factor
$P$ is onto this group: every odd-primary factor has trivial image.
Conjugation by $r$ preserves $P$ and acts trivially on its
target. Lemma~\ref{lem-qc-coprime-centralizer-value} therefore gives
\[
 a_*\in P\subset U_*/R_*,\qquad [a_*,r]=1,
 \qquad q(a_*)=\zeta.
\]
All these equalities take place in the quotient $\Gamma/R_*$.

Give its identity automorphism the specified peripheral
conjugators $1,a_*,1$ at $s,r,\tau^{-1}$, respectively.
Theorem~\ref{thm-qc-main-lifting}, with the closed normal subgroup
$U_*=F''$, lifts that automorphism and these conjugator images.
Choose the cusp's identity conjugator to lift literally to one.
The result is an automorphism $\Psi$ with
\[
 \Psi(s)=\beta s\beta^{-1},\quad
 \Psi(r)=ArA^{-1},\quad \Psi(\tau)=\tau,
 \qquad \beta\in R_*,\quad A\in U_*.
\]
Only the cusp conjugator is required to be literally one;
the square-frame conjugator retains its prescribed image one.
The automorphism is the identity modulo $R_*$, and both frames
are pure. Their uniqueness follows from
Lemma~\ref{lem-qc-pure-frame-uniqueness}.

Write $\Psi(s)=sf$, so $f=s\beta s\beta^{-1}\in R_*$.
The fixed product $\Psi(s)\Psi(r)=sr$ then gives
$\Psi(r)=f^{-1}r$. The square relation gives $sfs=f^{-1}$.
The cube relation gives
$f^{-1}f(y,z)^{-1}f(z,x)^{-1}=1$, whose inverse and cyclic
rotation give the multiplier-one three-cycle relation.
As $\Psi$ is the identity on $S_3$, it restricts to an
automorphism of $F$; this restriction sends
$x\mapsto x$ and $y\mapsto f^{-1}yf$.
Moreover $R_*\subset\gamma_2(U_*)=U_*'=F'''$, so $f\in F'$.
These are exactly the defining conditions for $e=(1,f)\in H_1$.
No further normalization is needed.

The frames of this element are $\beta_e=\beta$, $A_e=A$.
Since $\beta\in R_*\subset F'''$, its abelianization is zero,
giving $\rho_e=0$. The signed map $q_{12}$ kills $R_*$ too,
because its image of $U_*$ is the same cyclic group of order two.
Thus $q_{12}(\beta)=I$. The projective value of $A$ is
$\zeta$; injectivity of the signed pure image into $Q_{12}$
gives $q_{12}(A)=5I$.
At three the normalized frames are consequently $T_e=-I$,
$W_e=I$, giving $\delta_1(e)=1$ and then $\Delta(e)=1$.
The identities of the induced quotient actions follow from
$\Psi\equiv1\pmod{R_*}$ and
$R_*\subset F'''\subset\Gamma''$.
\end{proof}

\begin{corollary}\label{cor-qc-global-cm-quadratic-independence}
The character $\Delta$ is nonzero and lies outside the span of
all continuous quadratic characters factoring through the action
on $F/F''$, or through the modular action on $\Gamma/\Gamma''$.
In particular $\Delta$ and the $\vartheta_p$, for
$p\equiv5\pmod{12}$, are linearly independent, and
\[
 (\Delta,(\vartheta_p)_p):H_1\longrightarrow
       \F_2\times\prod_{p\equiv5\ (12)}\F_2
\]
is onto. Its kernel is a closed subgroup, and
\[
 G_{\Q}\subseteq\GT\subsetneq\ker\Delta\subsetneq\GTz,
 \qquad [\GTz:\ker\Delta]=2.
\]
Both fibres of $\Delta$ contain multiplier-one elements
outside $\GT$.
\end{corollary}
\begin{proof}
The element of Theorem~\ref{thm-qc-deep-cm-witness} acts
identically on both displayed metabelian quotients. Every
character factoring through either action therefore takes
value zero on it, whereas $\Delta$ takes value one.
For this element, the scalar $\mathcal A_e$ on $F'/F''$
is one and the multiplier is one, so all the beta evaluations
$B_e(a,b)$ and all their four-evaluation ratios are one.
Thus $\vartheta_p(e)=0$ for every $p$.
Evaluation at $e$ first removes the coefficient of $\Delta$
in any finite linear relation, and Theorem~\ref{thm-qc-main-quadratic}
removes the remaining coefficients.
Corollary~\ref{cor-qc-cm-parity-kernel} realizes every theta
tuple in $\ker\delta_1$. Multiplication by $e$ changes its
$\Delta$ coordinate from zero to one without changing the tuple.
This proves the joint surjectivity. Choose a theta tuple with
its coordinate at five equal to one. Its preimages with either
$\Delta$ value are outside $\GT$, since $\vartheta_5$ vanishes
there. This proves both fibre assertions and the strict inclusion
$\GT\subsetneq\ker\Delta$. Continuity gives the closed kernels,
and the nonzero character has index-two kernel. The remaining
containments follow from Theorem~\ref{thm-qc-global-cm-character}
and the stated Galois embedding.
\end{proof}

\begin{corollary}\label{cor-qc-generators-and-indices}
The minimal cardinality of a topological generating set of each of
$\GTz$ and $H_1$ is $\aleph_0$. Moreover
\[
 [\GTz:\GT]=[\ker\Delta:\GT]=2^{\aleph_0}.
\]
The subgroup $\GT$ is closed and nowhere dense both in $\GTz$
and in $\ker\Delta$.
\end{corollary}
\begin{proof}
Corollary~\ref{cor-qc-global-cm-quadratic-independence} maps
$H_1$ onto the product of the theta coordinates, and maps
$H_1\cap\ker\Delta$ onto that same product. This product has
finite elementary abelian two-quotients of arbitrarily large
dimension. A group generated topologically by $d$ elements
maps to a finite elementary abelian group generated by at most
$d$ elements. Thus neither $H_1$ nor $\GTz$ is finitely
generated.

Both groups are compact and metrizable. Indeed a finitely
generated free profinite group has only finitely many maps to
each finite group, and the finite groups have countably many
isomorphism classes. Its finite quotients therefore give a
countable topological basis. The same holds for
$\widehat\Z^\times$, and the two groups in question are closed
subspaces of $\widehat\Z^\times\times\widehat F_2$.
Choose one point in every nonempty member of a countable basis
for either group. The resulting countable dense set generates
a dense subgroup, proving the upper bound $\aleph_0$.

Every theta coordinate vanishes on $\GT$. Hence the theta map
induces surjections of the coset spaces
\[
 \GTz/\GT\longrightarrow\prod_{p\equiv5\ (12)}\F_2,
 \qquad
 (\ker\Delta)/\GT\longrightarrow\prod_{p\equiv5\ (12)}\F_2.
\]
The second map is onto by the multiplier-one kernel
surjectivity already cited. These targets have cardinality
$2^{\aleph_0}$. On the other hand, the countable finite-quotient
description embeds $\GTz$ into a countable product of finite
sets, so $|\GTz|\le2^{\aleph_0}$. The two indices follow.

The pentagon equation is a continuous word equation, so $\GT$
is closed. A subgroup with nonempty interior is open; an open
subgroup of a compact group has finite index. The two proved
indices exclude this in each ambient group. Since $\GT$ is
closed, it is nowhere dense in both.
\end{proof}

\begin{corollary}\label{cor-qc-arithmetic-quadratic-summand}
Let $G$ be either $\GT$ or $\GTz$, with the specified embedding
of $G_{\Q}$, and put
\[
 G^{\rm ab}=G/\overline{[G,G]},\qquad
 K_G=\ker\bigl(\bar\lambda:G^{\rm ab}\to\widehat\Z^\times\bigr).
\]
The Galois embedding and the cyclotomic character define a
continuous section $s_G:\widehat\Z^\times\to G^{\rm ab}$
of $\bar\lambda$. The exact isomorphism is
\[
 G^{\rm ab}\xrightarrow{\ \sim\ }\widehat\Z^\times\times K_G,
 \qquad
 a\longmapsto\bigl(\bar\lambda(a),
                 a\,s_G(\bar\lambda(a))^{-1}\bigr).
\]
Let $\pi_K:G\to K_G$ be the second coordinate of this map.
For every finite abelian group $A$, pullback gives a bijection
\[
 \pi_K^*:\Hom_{\rm cts}(K_G,A)
   \xrightarrow{\ \sim\ }
 \{\psi\in\Hom_{\rm cts}(G,A):\psi|_{G_{\Q}}=1\}.
\]
For $A=\F_2$ the trivial value in this notation is zero.
For $G=\GTz$, this quadratic character space has dimension
$\aleph_0$. The character induced by $\Delta$ on $K_G$ is
nonzero and does not generate that space.
\end{corollary}
\begin{proof}
Kronecker--Weber identifies $G_{\Q}^{\rm ab}$ with
$\widehat\Z^\times$ by the cyclotomic character
\cite[Chapter~I, Theorem~4.16, pp.~49--50]{MilneCFT}.
The composite $G_{\Q}\to G\to G^{\rm ab}$ factors through
this abelianization, defining $s_G$. Its composite with
$\bar\lambda$ is the identity. Since $G^{\rm ab}$ is
abelian, the displayed map is a homomorphism with continuous
inverse $(u,k)\mapsto s_G(u)k$. This proves the stated
topological splitting.

The image of $G_{\Q}$ in $G^{\rm ab}$ is precisely
$s_G(\widehat\Z^\times)$. Every homomorphism from $G$ to
a finite abelian group factors through $G^{\rm ab}$.
It is trivial on that image exactly when, under the displayed
splitting, it is obtained by projecting onto $K_G$ and then
applying a character of $K_G$. This proves the pullback
bijection with its exact map.

For completeness this also identifies the elementary
quotient used earlier. The map $g\mapsto\pi_K(g)\bmod2K_G$
induces an isomorphism
\[
 G/\overline{\langle [G,G],\{g^2:g\in G\},G_{\Q}\rangle}
       \xrightarrow{\ \sim\ }K_G/2K_G.
\]
Indeed the first quotient first kills the commutators, then
the arithmetic factor $s_G(\widehat\Z^\times)$ and the
squares; the displayed splitting identifies the resulting
kernel exactly with those three generated closed subgroups.
The subgroup $2K_G$ is closed because it is the continuous
image of the compact group $K_G$.
For $G=\GTz$, Corollary~\ref{cor-qc-maximal-elementary-quotient}
therefore gives the asserted dimension, or equivalently it
follows from its character-space assertion and $\pi_K^*$.
Theorem~\ref{thm-qc-global-cm-character} makes $\Delta$
trivial on $G_{\Q}$, so it corresponds to a character of
$K_G$. It is nonzero by
Theorem~\ref{thm-qc-deep-cm-witness}. Its span has dimension
one, whereas the whole space has dimension $\aleph_0$.
\end{proof}

\subsection{Directed residuals and the congruence limit}
The finite-image characterization of the residual also determines the following inverse limit.

\begin{lemma}\label{lem-qc-directed-residuals}
For a closed subgroup $V$ of a profinite group, write
$R_{\rm nil}(V)=\bigcap_{n\ge1}\gamma_n(V)$, with closed lower central
terms. For every downward-directed family $(V_i)_i$ of closed
subgroups of a profinite group $G$,
\[
 R_{\rm nil}\left(\bigcap_iV_i\right)=\bigcap_iR_{\rm nil}(V_i).
\]
For every closed normal subgroup $V\triangleleft G$, its
residual $R=R_{\rm nil}(V)$ satisfies
\[
 R=\overline{[R,V]}=\overline{[R,G]}.
\]
\end{lemma}
\begin{proof}
Let $q:G\to E$ be a continuous finite quotient. Images commute
with downward-directed intersections of closed subgroups:
for an element lying in every image, the closed subsets of its
compact fibre have the finite intersection property. Moreover
$q(\gamma_n(V))=\gamma_n(q(V))$, by induction on $n$ using
commutators and continuity. Therefore
\[
 q(R_{\rm nil}(V))=\bigcap_n\gamma_n(q(V))=R_{\rm nil}(q(V)).
\]
The finite downward-directed family $(q(V_i))_i$ has a least
member. Choose a member of minimal order; a common lower
member with any other one must equal that chosen member, so
it is contained in every member. Thus this least member is
$q(\bigcap_iV_i)$. The family $(R_{\rm nil}(V_i))_i$ is also downward
directed, and consequently
\[
 q\left(\bigcap_iR_{\rm nil}(V_i)\right)
 =\bigcap_iR_{\rm nil}(q(V_i))
 =R_{\rm nil}\left(q\left(\bigcap_iV_i\right)\right)
 =q\left(R_{\rm nil}\left(\bigcap_iV_i\right)\right).
\]
Closed subgroups with the same images in all finite quotients
are equal: an element outside a closed subgroup has an open
coset disjoint from it, and the open normal core gives a finite
quotient separating them. This proves the first equality.

In a finite group the lower central series stabilizes, so
$R_{\rm nil}(q(V))=[R_{\rm nil}(q(V)),q(V)]$. Applying the image formula just
proved gives
\[
 q(R)=q\bigl(\overline{[R,V]}\bigr)
\]
for every finite quotient. The same separation argument proves
$R=\overline{[R,V]}$. When $V$ is normal in $G$, its
characteristic subgroup $R$ is normal in $G$. Hence
\[
 R=\overline{[R,V]}\subseteq\overline{[R,G]}\subseteq R,
\]
which proves the second assertion.
\end{proof}

\begin{corollary}\label{cor-qc-congruence-residual-limit}
For the modular group $\Gamma=\widehat{C_2*C_3}$, use its
integral matrices $S,R$ to define
\[
 q_N:\Gamma\longrightarrow
 Q_N=\mathrm{SL}_2(\Z/N)/\langle-I\rangle,
 \qquad s\longmapsto[S],\quad r\longmapsto[R],
 \qquad 12\mid N.
\]
Put $U_N=\ker q_N$, $K_{\rm cong}=\bigcap_{12\mid N}U_N$
and $T=\bigcap_{12\mid N}R_{\rm nil}(U_N)$. Then
\[
 T=R_{\rm nil}(K_{\rm cong}),\qquad
 \Gamma/T\xrightarrow{\ \sim\ }
       \varprojlim_{12\mid N}\Gamma/R_{\rm nil}(U_N),
 \quad
 \gamma T\longmapsto(\gamma R_{\rm nil}(U_N))_N.
\]
Every positive peripheral automorphism of this inverse limit,
with specified three conjugators there, lifts to an
automorphism of $\Gamma$ with those conjugator images. One
specified identity conjugator can be lifted literally to one.
\end{corollary}
\begin{proof}
For $N\mid M$, reduction gives $U_M\subseteq U_N$ and
$R_{\rm nil}(U_M)\subseteq R_{\rm nil}(U_N)$, defining the stated transition maps.
Common multiples make the family downward directed, so
Lemma~\ref{lem-qc-directed-residuals} gives $T=R_{\rm nil}(K_{\rm cong})$.
The displayed coordinate map has kernel $T$. It is onto: a
finite collection of coordinates of any inverse-limit point
is dominated by their least common multiple, and that
coordinate has a lift in $\Gamma$. The corresponding closed
fibres in $\Gamma$ have the finite intersection property, so
compactness gives a simultaneous lift of every coordinate.
The induced continuous bijection from the compact group
$\Gamma/T$ to the Hausdorff inverse limit is a homeomorphism.
Finally $K_{\rm cong}$ is closed and normal in $\Gamma$.
Theorem~\ref{thm-qc-main-lifting}, applied to this subgroup
and the established identification, proves the lifting assertion
with its specified conjugators.
\end{proof}

\subsection{The exact affine sewing projection}

The same signed comparison determines a finite projection of the
multiplier-one genus-one sewing word. The conclusion below concerns
the displayed homomorphisms and retains the complete word.

\begin{proposition}\label{prop-qc-mod-twelve-sewing}
For every $g=(1,f)\in H_1$, put $t=8\rho_g$ and define
$q_m:F\to\mathrm{SL}_2(\Z/m)$ by $x\mapsto U^2$, $y\mapsto L^2$.
Then
\[
 q_{12}(f)=\begin{pmatrix}1&-t\\-t&1+t^2\end{pmatrix}\pmod{12}.
\]
The signed frames
\[
 \widetilde T_g=q_{12}(A_g)^{-1}U^{8\rho_g},\qquad
 \widetilde W_g=q_{12}(\beta_g)^{-1}U^{8\rho_g}
\]
are the identity modulo four and reduce to $T_g,W_g$ modulo
three. Thus they are continuous homomorphisms on $H_1$ into
$\{I\}\times C_{\mathrm{SL}_2(\F_3)}(R)$ and
$\{I\}\times C_{\mathrm{SL}_2(\F_3)}(S)$, respectively.
In $\widehat B_4=\langle a,b,c\rangle$, set
\[
 E_1=(aba)^4,\qquad E_3=(cbc)^4,\qquad
 E_2=cbab^{-1}c^{-1},
\]
and retain the word
\[
\begin{split}
 \mathcal R_\rho(f)={}&f(E_3,a)c^{-8\rho}f(b^2,c^2)
 f(E_2,E_3)f(E_1,E_2)\\
 &\hspace{15mm}\cdot f(a^2,b^2)a^{8\rho}f(c,E_1).
\end{split}
\]
For every positive integer $m$, there is a continuous homomorphism
\[
 \eta_m:\widehat B_4\longrightarrow
 (\Z/m)^2\rtimes\mathrm{SL}_2(\Z/m),\qquad
 a\longmapsto(0,U),\quad b\longmapsto(0,L),\quad
 c\longmapsto(e_1,U),
\]
where $(v,M)(w,N)=(v+Mw,MN)$ and $e_1=(1,0)^T$.
Writing $q_m(f)=\left(\begin{smallmatrix}A&B\\C&D\end{smallmatrix}\right)$,
its exact value is
\[
 \eta_m(\mathcal R_\rho(f))
       =\left(\binom{-B-8\rho A}{A-1},I\right).
\]
In particular $\eta_{12}(\mathcal R_\rho(f))=1$ for every
$g\in H_1$, including the element of Theorem~\ref{thm-qc-deep-cm-witness}.
\end{proposition}
\begin{proof}
Modulo four the pure images $U^2,L^2$ commute, so
$q_4(f)=I$ because $f\in F'$. At three,
Proposition~\ref{prop-qc-cm-parity-one} gives
\[
 q_3(f)=S U^{2\rho_g}S^{-1}U^{-2\rho_g}
       =\begin{pmatrix}1&-2\rho_g\\-2\rho_g&1+4\rho_g^2\end{pmatrix}.
\]
The displayed matrix with $t=8\rho_g$ has these same reductions
at four and three. The Chinese remainder isomorphism proves
the signed identity modulo twelve.

The cubic frame has abelianization zero by
Lemma~\ref{lem-qc-pure-frame-uniqueness}, and the square frame
has abelianization $(-\rho_g,-\rho_g)$ with $\rho_g$ even
\cite[Lemma~7(c)]{Hexagon940}. Since the pure image modulo four
is an elementary abelian two-group, both frames have image one
there. Also $U^{8\rho_g}=I$ modulo four. Reduction modulo three
identifies their signed frames with $T_g,W_g$, whose domains and
homomorphism laws were proved in
Proposition~\ref{prop-qc-cm-parity-one}. The Chinese remainder
isomorphism proves the asserted signed homomorphism laws.

All three braid relations hold for the proposed affine images.
For $aba=bab$ this is $ULU=LUL$ with zero translation.
For $bcb=cbc$, the translations are respectively
$Le_1=(1,-1)^T$ and $e_1+ULe_1=(1,-1)^T$, and their
linear parts agree by the same identity. The images of $a,c$
commute because $Ue_1=e_1$. Thus the presentation gives a map
to the finite affine group and hence a continuous map on the
profinite completion.

The images of $E_1,E_3$ are both the identity.
Indeed $S=ULU$ has $S^2=-I$, and the image of $cbc$ is
$((1,-1)^T,S)$; its fourth power is one because
$I+S+S^2+S^3=0$.
Since $f\in F'$, its evaluation is one whenever either
argument is one. The four terms involving $E_1$ or $E_3$
therefore disappear in this affine image.

Put $v_0=(0,-1)^T$ and write $T_{v_0}=(v_0,I)$.
It commutes with the image of $b$, since $Lv_0=v_0$, and
conjugates the image of $a$ to the image of $c$, since
$(I-U)v_0=e_1$. The two-cycle equation consequently gives,
for $Q=q_m(f)$,
\[
 \eta_m(f(b^2,c^2))
   =T_{v_0}(0,Q^{-1})T_{v_0}^{-1}
   =((I-Q^{-1})v_0,Q^{-1}).
\]
Multiplying by $\eta_m(f(a^2,b^2))=(0,Q)$ leaves the
translation $(I-Q^{-1})v_0=(-B,A-1)^T$.
With $t=8\rho$ modulo $m$, the remaining factors have
$\eta_m(c^{-t})=(-t e_1,U^{-t})$ and
$\eta_m(a^t)=(0,U^t)$. Their product is
\[
 \left(-t e_1+U^{-t}\binom{-B}{A-1},I\right)
   =\left(\binom{-B-tA}{A-1},I\right),
\]
as asserted. At modulus twelve, the first signed identity gives
$A=1$ and $B=-t$, so the translation is zero.
\end{proof}

\section{Why one finite nilpotent quotient is insufficient}
\label{sec-qc-peripheral-finite-obstruction}

We exhibit a finite group generated by a product-one triple and a normal
subgroup whose nilpotent residual does not suffice to correct prescribed
conjugator cosets. The quotient automorphism in the example is the identity,
and the conjugated first two elements still generate the whole group.
The obstruction is an explicit central sign in a central product of
$\operatorname{SL}_2(\F_5)$ and $\operatorname{SL}_2(\F_3)$. A quaternion quotient detects the same
obstruction, explaining why the example cannot arise from the corresponding
full pronilpotent quotient of a free profinite group.

For a group $H$, write $\gamma_{\infty}(H)=\bigcap_{n\geq1}\gamma_n(H)$, with
closed lower central terms when $H$ is profinite. If $D\leq G$, write
$g^D=\{dgd^{-1}:d\in D\}$.

\begin{theorem}\label{thm-qc-peripheral-finite-obstruction}
There exist a finite group $G=\langle g_1,g_2\rangle$, a normal subgroup
$N\trianglelefteq G$, and elements $a_1,a_2,a_3\in G$ with the following
properties. Put $g_3=(g_1g_2)^{-1}$, $D=\gamma_{\infty}(N)$, and
$h_i=a_ig_ia_i^{-1}$. Then
\[
|G|=1440,\qquad |N|=480,\qquad |D|=120,\qquad G/D\cong A_4,
\]
and
\[
h_iD=g_iD\quad(1\leq i\leq3),\qquad
G=\langle h_1,h_2\rangle,\qquad
1\notin h_1^D h_2^D h_3^D.
\]
One may take $a_2=a_3=1$. In particular, the finite quotient datum is an
identity automorphism with specified peripheral conjugators, but those
conjugator cosets cannot be corrected by $D$.
\end{theorem}

\begin{lemma}\label{lem-qc-peripheral-central-sign}
In $S=\operatorname{SL}_2(\F_5)$, put
\[
A=\begin{pmatrix}0&1\\4&1\end{pmatrix},\qquad
B=\begin{pmatrix}0&1\\4&3\end{pmatrix},\qquad
C=\begin{pmatrix}2&2\\1&4\end{pmatrix}.
\]
Then $S=\langle A,B\rangle$, $ABC=I$, and
\[
I\in A^S B^S C^S,\qquad -I\notin A^S B^S C^S.
\]
\end{lemma}

\begin{proof}
We first establish generation, then exclude the opposite central sign.
Direct multiplication gives $C=(AB)^{-1}$ and
\[
(A^{-1}B)^2=\begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad
(AB^{-1})^2=\begin{pmatrix}1&0\\1&1\end{pmatrix}.
\]
The elementary matrices on the right generate $\operatorname{SL}_2(\F_5)$ by row
operations, proving generation and the first inclusion.

Suppose $uvw=-I$, with $u\in A^S$, $v\in B^S$, and $w\in C^S$.
Simultaneous conjugation permits $u=A$. Since
$\operatorname{tr} A=\operatorname{tr} C=1$ and $\operatorname{tr} B=-2$, the equation forces
$\operatorname{tr}(Av)=\operatorname{tr}(-w^{-1})=-1$. Write
\[
v=-I+\begin{pmatrix}r&s\\t&-r\end{pmatrix}.
\]
The determinant condition gives $r^2+st=0$, while the trace condition
gives $t-s-r=0$. Hence $r^2+rs+s^2=0$. This quadratic form has no
nonzero zero over $\F_5$, because its discriminant $-3=2$ is a
nonsquare. Thus $r=s=t=0$ and $v=-I$, contradicting $v\in B^S$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-qc-peripheral-finite-obstruction}]
We place the sign obstruction in a central product whose nilpotent
residual is the first factor. Let $S,A,B,C$ be as in Lemma~\ref{lem-qc-peripheral-central-sign}. The group $S$ is perfect:
conjugation by $\operatorname{diag}(2,3)$ multiplies the parameter in
each elementary unipotent subgroup by $4$, so the elementary matrix
of parameter $1$ is the commutator with the elementary matrix of
parameter $2$. Since these elementary matrices generate $S$, we have
$[S,S]=S$.

Over $\F_3$, put
\[
E=\operatorname{SL}_2(\F_3),\qquad
i=\begin{pmatrix}0&1\\2&0\end{pmatrix},\qquad
t=\begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad
j=\begin{pmatrix}1&1\\1&2\end{pmatrix}.
\]
The matrices satisfy $i^2=j^2=-I$ and $ji=-ij$. The subgroup
\[
Q=\{\pm I,\pm i,\pm j,\pm ij\}
\]
is quaternion of order eight and is preserved by conjugation by $t$.
Moreover $i,t$ generate $E$: $t$ is an elementary upper unipotent, and
conjugation by $i$ supplies a lower unipotent. Thus $Q$ is normal in
$E$, and $E/Q$ has order three. In particular, $E$ is solvable. The
quotients $E/\{\pm I\}$ and $Q/\{\pm I\}$ are $A_4$ and its normal
Klein four subgroup.

Form
\[
G=(S\times E)/\langle(-I,-I)\rangle.
\]
Use brackets for its elements. Let $D$ be the image of $S\times\{I\}$
and $N$ the image of $S\times Q$. The embedding $S\to D$ is
injective. Since $|S|=120$ and $|E|=24$, the displayed group orders
follow. Also $G/D\cong A_4$ and $N/D\cong V_4$. The identities
$[S,S]=S$ and $[Q,Q]=\{\pm I\}$ give
\[
[N,N]=D,\qquad [D,N]=D,
\]
so $\gamma_{\infty}(N)=D$.

Define
\[
g_1=[(A,i)],\qquad g_2=[(B,t)],\qquad
g_3=[(C,(it)^{-1})].
\]
Their product is one. The subgroup of $S\times E$ generated by
$(A,i),(B,t)$ projects onto each factor. Any common quotient of the
two factors is both perfect and solvable, hence trivial. The elementary
subdirect-product argument therefore makes this subgroup all of
$S\times E$, proving $G=\langle g_1,g_2\rangle$.

Take $a_1=[(I,j)]$ and $a_2=a_3=1$. Then
\[
h_1=[(A,-i)]=[(-A,i)],\qquad h_2=g_2,\qquad h_3=g_3.
\]
The images of $i,j$ commute in $Q/\{\pm I\}$, so $h_iD=g_iD$ for
each $i$. Moreover $B^5=-I$, so $-A,B$ generate $S$; the same
subdirect-product argument proves $G=\langle h_1,h_2\rangle$.

Every element $d_k\in D$ has a unique representative $(s_k,I)$.
The product of the three resulting $D$-conjugates of the $h_k$ is
\[
[( -uvw,I)],\qquad u\in A^S,\quad v\in B^S,\quad w\in C^S.
\]
This is the identity in $G$ precisely when $uvw=-I$: its second
coordinate is $I$, so it cannot represent the nonidentity element
$(-I,-I)$ of the central subgroup being factored out. Lemma~\ref{lem-qc-peripheral-central-sign}
excludes this possibility.
\end{proof}

The full pronilpotent quotient retains more information than the quotient
$G/D$ in Theorem~\ref{thm-qc-peripheral-finite-obstruction}. The following observation makes the
distinction explicit.

\begin{proposition}\label{prop-qc-peripheral-full-quotient-excludes}
Let $\Lambda=\widehat F_2=\langle x_1,x_2\rangle$, put
$x_3=(x_1x_2)^{-1}$, and let $q:\Lambda\twoheadrightarrow G$ send
$x_1,x_2$ to $g_1,g_2$. Set $U=q^{-1}(N)$, $R=\gamma_{\infty}(U)$, and
$\bar\Lambda=\Lambda/R$, and write $\bar x_i$ for the image of $x_i$.
There is no homomorphism
$\alpha:\bar\Lambda\to\bar\Lambda$ and conjugators $\bar c_i$ such
that
\[
\alpha(\bar x_i)=\bar c_i\bar x_i\bar c_i^{-1}
\]
and the images of the $\bar c_i$ in $G/D$ are $a_1D,1,1$.
\end{proposition}

\begin{proof}
Continuous maps of profinite groups commute with the nilpotent residual
when the target is finite: images commute with each lower central term,
and compactness commutes the image with their descending intersection.
Hence $q(R)=\gamma_{\infty}(N)=D$.

There is also a homomorphism
\[
e:\Lambda\longrightarrow E,\qquad e(x_1)=i,\quad e(x_2)=t.
\]
Its composite to $E/\{\pm I\}$ agrees with the composite of $q$ to
$G/D$. Therefore $e(U)=Q$, which is nilpotent, and $e(R)=1$. Write
$\bar e:\bar\Lambda\to E$ for the resulting homomorphism.

The asserted finite conjugator images would imply
\[
\bar e(\bar c_1)\in\{j,-j\},\qquad
\bar e(\bar c_2),\bar e(\bar c_3)\in\{I,-I\}.
\]
Consequently the images under $\bar e\alpha$ of the three peripheral
generators would be $-i$, $t$, and $(it)^{-1}$. Their product is $-I$,
contradicting $x_1x_2x_3=1$.
\end{proof}

\section{Conclusion and remaining questions}
Theorem~\ref{thm-qc-main-quadratic} constructs a specific quadratic
quotient, and Corollary~\ref{cor-qc-maximal-elementary-quotient}
identifies the full elementary abelian two-quotient annihilating
$\GT$, or $G_{\Q}$. Further structural questions concern the
kernel of the specific character map and abelian quotients of higher
exponent. The restriction of every constructed coordinate to $\GT$
is zero. Consequently the map on the relative abelianization of
$\GT$ with respect to $G_{\Q}$ obtained by restricting these
coordinates is also zero; its structure requires further input.
The character $\Delta$ gives an additional coordinate: the element
of Theorem~\ref{thm-qc-deep-cm-witness} has $\Delta=1$ and
acts identically on both metabelian quotients considered there.
Corollary~\ref{cor-qc-global-cm-quadratic-independence} gives
the joint quotient with the beta-function characters.

\subsection*{Method and availability}
The mathematics is AI-produced. The construction, the proofs and the text were written
by runs of GPT-6 Astra (OpenAI, ChatGPT Pro mode) in November 2026. Claude Opus~5.5
(Anthropic) at effort max wrote the sentence of the abstract on the proper inclusion, which
restates Theorem~\ref{thm-qc-main-quadratic} and Corollary~\ref{cor-qc-generators-and-indices},
the end of the title, and the credits to Drinfeld's paper in Section~1. Nothing in the paper
is formalized. The records, with the program on peripheral central products, are in the
\href{\workbenchurl}{workbench}; their index is at \url{\recordurl}.

\end{document}